\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Full replica symmetry breaking at zero temperature and below the critical temperature for near-Sherrington-Kirkpatrick mixtures},pdfauthor={Yan Ru Pei},pdfkeywords={spin glasses, mixed p-spin model, Parisi formula, Parisi measure, zero temperature, positive temperature, full replica symmetry breaking, no overlap gap}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\U}{\mathcal U}
\newcommand{\Pc}{\mathcal P}
\newcommand{\Pw}{\widehat{\mathcal P}_w}
\newcommand{\Sg}{\mathcal S}
\newcommand{\qh}{\hat q}
\newcommand{\Gh}{\hat\Gamma}
\newcommand{\PM}{\mathrm{Pr}[0,1]}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\supp}{supp}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Full replica symmetry breaking at zero temperature\\ and below the critical temperature\\ for
near-Sherrington--Kirkpatrick mixtures\thanks{Version~2, November 2026. Version~1, Zenodo record 24022895
(\href{https://doi.org/10.5281/zenodo.24022895}{doi:10.5281/zenodo.24022895}), also posted on alphaXiv, was titled
``Full replica symmetry breaking at zero temperature for near-Sherrington--Kirkpatrick mixtures''. Version~2 adds the
results at positive temperature (Sections~\ref{sec:results-T} and~\ref{sec:positive} and
Appendix~\ref{app:curvature}, with related remarks in Sections~\ref{sec:intro} and~\ref{sec:discussion}). It also
corrects a statement of version~1, that hypothesis~(H) of~\cite{Pei2610} was open for genuinely mixed covariances: it
was already known for covariances $\beta^2\xi$ that are $C^4$-close to $t^2/2$ with
$\beta^2\xi''(0)>1$~\cite[Proposition~8.4(b)]{Pei2610} (Section~\ref{sec:discussion}).
The zero-temperature results and the numbers of all results of version~1 are unchanged. Subsections~1.3--1.5 and
Section~7 of version~1 are now Subsections~1.4--1.6 and Section~8, equation~(1.6) is now~(1.9), and the time-changed
order parameter written $\beta$ in Sections~2--5 of version~1 is now written $\zeta$.}}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
For the mixed even $p$-spin Ising spin glass without external field, we study the Parisi measure when
$(\xi'')^{-2}$ is concave on $(0,1]$, equivalently $\xi''\xi''''\ge3(\xi''')^2$ on $(0,1)$; for
$\xi(t)=t^2/2+\varepsilon t^4$ this holds exactly when $\varepsilon\le1/60$. At zero temperature we prove that every
minimizer $\gamma$ of the zero-temperature Parisi functional is smooth and strictly increasing on $[0,1)$, with
$\gamma(0)=0$, so the zero-temperature Parisi measure has support $[0,1)$. These mixtures therefore satisfy the
no-overlap-gap assumption of El Alaoui, Montanari and Sellke, so for every $\eta>0$ their message-passing algorithm
finds, with probability tending to one, a configuration within $\eta N$ of the ground-state energy. At inverse
temperature $\beta>0$ we prove that the Parisi measure is $\delta_0$ if $\beta^2\xi''(0)\le1$, and that otherwise its
support is an interval $[0,q_\beta]$ with $0<q_\beta<1$, it has no atom at $0$, and its distribution function is
smooth on $[0,q_\beta)$. For every even mixture, at zero and at positive temperature, no gap of the support lies
inside an interval on which $\xi''\xi''''\ge3(\xi''')^2$, and without a $2$-spin term every zero-temperature
minimizer has an atom at $0$ followed by a gap. The proofs use a strict convexity inequality from a recent
unrefereed proof of full support for the Sherrington--Kirkpatrick model; at positive temperature they use its
finite-step form.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the question}

Let $\Sigma_N=\{-1,1\}^N$. The mixed even $p$-spin model without external field has the Hamiltonian
\[
H_N(\sigma)=\sum_{p\ge1}\frac{c_{2p}}{N^{(2p-1)/2}}\sum_{i_1,\dots,i_{2p}=1}^Ng_{i_1\cdots i_{2p}}\,
\sigma_{i_1}\cdots\sigma_{i_{2p}},\qquad\sigma\in\Sigma_N,
\]
where the $g_{i_1\cdots i_{2p}}$ are i.i.d.\ standard Gaussian variables and the real coefficients $c_{2p}$ are
not all zero and satisfy $\sum_p2^{2p}c_{2p}^2<\infty$~\cite{AC17}. Its covariance is
$\E H_N(\sigma^1)H_N(\sigma^2)=N\xi(R_{12})$, with overlap $R_{12}=N^{-1}\sum_i\sigma^1_i\sigma^2_i$ and
\begin{equation}\label{eq:xi}
\xi(t)=\sum_{p\ge1}c_{2p}^2t^{2p}.
\end{equation}
We call such a $\xi$ a \emph{mixed even covariance}. It is real-analytic on $(-2,2)$, and on $[0,1]$
\begin{equation}\label{eq:xi-facts}
\xi''>0\ \text{on }(0,1],\qquad\xi'''\ge0,\qquad\xi'''(0)=0,\qquad\xi''(0)=2c_2^2.
\end{equation}
The Sherrington--Kirkpatrick (SK) model~\cite{SK1975} is $\xi(t)=t^2/2$.

The ground-state energy is given by a variational problem of Auffinger and Chen~\cite{AC17}. Let $\U$ be the
set of nonnegative, nondecreasing, right-continuous functions $\gamma:[0,1)\to[0,\infty)$ with
$\int_0^1\gamma(t)\,\dd t<\infty$, and let $\mu_\gamma$ be the Stieltjes measure on $[0,1)$ with
$\mu_\gamma([0,t])=\gamma(t)$. It is locally finite, $\mu_\gamma(\{0\})=\gamma(0)$, and its total mass may be
infinite. Supports are taken in the relative topology of $[0,1)$. For $\gamma\in\U$ let $\Psi_\gamma$ be the
solution of
\begin{equation}\label{eq:parisi-pde}
\partial_t\Psi=-\frac{\xi''(t)}2\bigl(\partial_x^2\Psi+\gamma(t)(\partial_x\Psi)^2\bigr),\qquad\Psi(1,x)=|x|,
\end{equation}
which is explicit by the Cole--Hopf transformation when $\gamma$ is a step function, and is extended to $\U$
by the bound $|\Psi_\gamma-\Psi_{\gamma'}|\le2\xi''(1)\|\gamma-\gamma'\|_{L^1}$~\cite[Corollary~2]{AC17}. The
zero-temperature Parisi functional is
\begin{equation}\label{eq:functional}
\Pc_\xi(\gamma)=\Psi_\gamma(0,0)-\frac12\int_0^1\xi''(t)\,t\,\gamma(t)\,\dd t,
\end{equation}
and~\cite[Theorem~1]{AC17} gives, almost surely,
\begin{equation}\label{eq:gse}
\lim_{N\to\infty}\frac1N\max_{\sigma\in\Sigma_N}H_N(\sigma)=\inf_{\gamma\in\U}\Pc_\xi(\gamma).
\end{equation}
The infimum is attained (Remark~\ref{rem:existence}), and the minimizer is unique~\cite[Theorem~4]{CHL}. We
never use uniqueness: every statement below concerns every minimizer. A minimizer arises from the
positive-temperature Parisi measures, rescaled, in the zero-temperature limit~\cite[\S3]{AC17}, and
$\mu_\gamma$ is called the Parisi measure at zero temperature~\cite{ACZ}.

At inverse temperature $\beta>0$ the order parameter is a probability measure. Let $\PM$ be the set of probability
measures on $[0,1]$ and $\alpha_\mu(t)=\mu([0,t])$ the distribution function of $\mu\in\PM$, and let $\Phi_\mu$ be
the solution of
\begin{equation}\label{eq:parisi-pde-T}
\partial_t\Phi=-\frac{\beta^2\xi''(t)}2\bigl(\partial_x^2\Phi+\alpha_\mu(t)(\partial_x\Phi)^2\bigr),\qquad
\Phi(1,x)=\log\cosh x,
\end{equation}
which is explicit by the Cole--Hopf transformation when $\mu$ has finitely many atoms and extends to every $\mu$ by
continuity~\cite[\S2]{AC15}. The Parisi functional
\begin{equation}\label{eq:functional-T}
\Pc_\beta(\mu)=\log2+\Phi_\mu(0,0)-\frac{\beta^2}2\int_0^1\xi''(t)\,t\,\alpha_\mu(t)\,\dd t
\end{equation}
gives the free energy, $\lim_NN^{-1}\E\log\sum_{\sigma\in\Sigma_N}e^{\beta H_N(\sigma)}=\inf_{\mu}\Pc_\beta(\mu)$
\cite{Talagrand,Panchenko}, and it has a unique minimizer $\mu_\beta$~\cite[Theorem~2 and Corollary~1]{ACu}, the
Parisi measure. With $W$ a standard Brownian motion, let $X=X^\mu$ solve
\begin{equation}\label{eq:X-T}
\dd X_t=\beta^2\xi''(t)\,\alpha_\mu(t)\,\partial_x\Phi_\mu(t,X_t)\,\dd t+\beta\,\xi''(t)^{1/2}\,\dd W_t,\qquad X_0=0,
\end{equation}
and put $\Gamma_\mu(t)=\E[\partial_x\Phi_\mu(t,X_t)^2]$, as in~\cite[(18)]{AC15} and~\cite[(11) and (13)]{C17}.

Parisi's solution~\cite{Parisi1979,Parisi1980} predicts full replica symmetry breaking: at low temperature,
and at zero temperature, the support of the Parisi measure should contain an interval. Auffinger, Chen and Zeng
proved that at zero temperature it has infinitely many points, for every mixture and external
field~\cite[Theorem~1]{ACZ}, and they called interval support at zero temperature an important open
question~\cite[Remark~1]{ACZ}. For the SK model, full support, $\supp\mu_\gamma=[0,1)$, was proved by
H.-B.~Chen~\cite[Theorem~1.3]{HBC}, and by a different argument in an AI-produced preprint released by
OpenAI~\cite[Theorem~1.1]{OAI281}, which has not been refereed. We are not aware of a full-support result at
zero temperature for any other Ising mixture. At positive temperature and zero field, Auffinger and Chen proved
that $0\in\supp\mu_\beta$, that the distribution function of $\mu_\beta$ is smooth on every interval contained in
the support, and that the support has at least three points at low enough temperature~\cite[Theorems~1(i), 2(ii)
and~3]{AC15}. For the SK model, Lopatto proved that the support is an interval $[0,q]$ at every inverse
temperature above~$1$~\cite[Theorem~1.1]{Lopatto}. For mixtures close to the critical SK covariance, that is, when
$\beta^2\xi''(0)>1$ and $\beta^2\xi$ is close to $t^2/2$ in $C^4([0,1])$, interval support was proved
in~\cite[Proposition~8.4(b)]{Pei2610}, which has not been refereed (Section~\ref{sec:earlier}).

The zero-temperature question matters for optimization. El Alaoui, Montanari and Sellke~\cite{EAMS} constructed a
message-passing algorithm for $H_N$ whose number of iterations depends only on the target accuracy. It reaches
the infimum of the Parisi functional over a larger class of order parameters, which need not be monotone,
whenever that infimum is attained~\cite[Theorem~3]{EAMS}. Their \emph{no-overlap-gap assumption at zero
temperature}~\cite[Assumption~2]{EAMS} asks for a minimizer of $\Pc_\xi$ over $\U$ that is strictly increasing on
$[0,1)$, that is, a minimizer with $\supp\mu_\gamma=[0,1)$. Under it, for every $\eta>0$ the algorithm
outputs a configuration $\sigma$ with $N^{-1}H_N(\sigma)\ge N^{-1}\max H_N-\eta$ with probability tending
to one~\cite[Corollary~2.2]{EAMS}. The assumption is believed to hold for SK and to fail for the pure $p$-spin
models with $p\ge3$~\cite[p.~8]{EAMS}. For SK it follows from full support~\cite[\S1]{HBC},
\cite[Corollary~7.3]{OAI281}; beyond SK we are not aware of an Ising mixture for which it has been verified. For
spherical spins the analogous condition is explicit: it is the concavity of $(\xi'')^{-1/2}$
\cite[Remark~2.3]{EAMS}, under which (together with $\xi'(1)<\xi''(1)$) Chen and Sen proved full replica symmetry
breaking at zero temperature~\cite[Proposition~2]{ChenSen}.

\subsection{Results at zero temperature}

For $\kappa>0$ consider the condition
\begin{equation*}\label{eq:Ck}\tag{C$_\kappa$}
\xi''(t)\,\xi''''(t)\ge\kappa\,\xi'''(t)^2\qquad\text{for all }t\in(0,1).
\end{equation*}
For $\alpha>0$ and a positive $C^2$ function $f$, $(f^{-\alpha})''=\alpha f^{-\alpha-2}\bigl((\alpha+1)f'^2-ff''\bigr)$.
Hence (C$_{\alpha+1}$) says exactly that $(\xi'')^{-\alpha}$ is concave on $(0,1]$. We use $\kappa=3$:
\begin{equation*}\label{eq:C3}\tag{C$_3$}
(\xi'')^{-2}\ \text{is concave on }(0,1],\quad\text{equivalently}\quad
\xi''(t)\,\xi''''(t)\ge3\,\xi'''(t)^2\ \text{ for all }t\in(0,1),
\end{equation*}
since $\bigl((\xi'')^{-2}\bigr)''=-2\xi''''(\xi'')^{-3}+6(\xi''')^2(\xi'')^{-4}$. The SK covariance satisfies~\eqref{eq:C3},
because $\xi'''\equiv0$.

The first theorem holds for every even mixture. It localizes the exclusion of gaps to the intervals on
which~\eqref{eq:C3} holds, and it identifies one obstruction to full support.

\begin{theorem}[general even mixtures]\label{thm:general}
Let $\xi$ be a mixed even covariance, let $\gamma$ be a minimizer of $\Pc_\xi$ over $\U$, and write
$\Sg_\gamma=\supp\mu_\gamma$.
\begin{enumerate}
\item[(i)] $0\in\Sg_\gamma$.
\item[(ii)] $\gamma$ is not constant on any interval $(a,1)$ with $0\le a<1$. In particular $\sup\Sg_\gamma=1$ and
$\gamma\not\equiv0$.
\item[(iii)] If $(t_a,t_b)$ is a connected component of $[0,1)\setminus\Sg_\gamma$ with $0\le t_a<t_b<1$, then
$\xi''\xi''''-3(\xi''')^2$ takes a negative value somewhere in $(t_a,t_b)$. Equivalently, no gap of $\Sg_\gamma$ lies
inside an interval on which $\xi''\xi''''\ge3(\xi''')^2$.
\item[(iv)] If $\xi''(0)=0$, then $\gamma(0)>0$ and $\mu_\gamma((0,b))=0$ for some $b>0$. In particular
$\Sg_\gamma\ne[0,1)$.
\end{enumerate}
\end{theorem}

Part~(i) is due to Chen, Handschy and Lerman~\cite[\S3.2]{CHL}, part~(ii) was stated by Auffinger, Chen and
Zeng~\cite[Remark~7]{ACZ}, and part~(iv) is the zero-temperature analogue of~\cite[Theorem~1(ii)]{AC15}; see
Section~\ref{sec:earlier}. Part~(iv) shows that a $2$-spin component is necessary for full support. Conversely,
\eqref{eq:C3} forces a $2$-spin component (Lemma~\ref{lem:two-spin}), and when~\eqref{eq:C3} holds on all of $(0,1)$,
parts (i)--(iii) exclude every gap.

\begin{theorem}[full support]\label{thm:main}
Let $\xi$ be a mixed even covariance satisfying~\eqref{eq:C3}. Then $\xi''(0)>0$, that is $c_2\ne0$, and every
minimizer $\gamma$ of $\Pc_\xi$ over $\U$ satisfies $\supp\mu_\gamma=[0,1)$. Equivalently, $\gamma(b)>\gamma(a)$
whenever $0\le a<b<1$. Moreover, let $X=X^\gamma$ be the solution of
\begin{equation}\label{eq:X}
\dd X_t=\xi''(t)\gamma(t)\,\partial_x\Psi_\gamma(t,X_t)\,\dd t+\xi''(t)^{1/2}\,\dd W_t,\qquad X_0=0,
\end{equation}
with $W$ a standard Brownian motion. Then
$\E[\partial_x\Psi_\gamma(t,X_t)^2]=t$ and $\xi''(t)\,\E[\partial_x^2\Psi_\gamma(t,X_t)^2]=1$ for every $0\le t<1$.
\end{theorem}

The solution of~\eqref{eq:X} exists on $[0,1)$ and is pathwise unique (Lemma~\ref{lem:diffusions}). Under~\eqref{eq:C3}
the minimizer is also regular.

\begin{corollary}[regularity]\label{cor:regularity}
Under~\eqref{eq:C3}, every minimizer satisfies $\gamma\in C^\infty([0,1))$, $\gamma(0)=0$ and $\gamma'(t)>0$ for
$0<t<1$, so that $\mu_\gamma=\gamma'(t)\,\dd t$.
\end{corollary}

\begin{corollary}[no overlap gap]\label{cor:eams}
Under~\eqref{eq:C3}, the mixture $\xi$ satisfies the no-overlap-gap assumption at zero
temperature~\cite[Assumption~2]{EAMS}. Consequently~\cite[Corollary~2.2]{EAMS} applies: for every $\eta>0$
there is an algorithm with the complexity of~\cite[Theorem~3]{EAMS} that outputs $\sigma^{\mathrm{alg}}\in\Sigma_N$
with $N^{-1}H_N(\sigma^{\mathrm{alg}})\ge\mathrm{OPT}_N-\eta$ with probability tending to one as $N\to\infty$,
where $\mathrm{OPT}_N=N^{-1}\max_{\sigma\in\Sigma_N}H_N(\sigma)$.
\end{corollary}

All results of this subsection rest on~\cite{OAI281}, which has not been refereed. We use its construction of the
solution of the SK equation, including the explicit formula~\cite[(2.3)]{OAI281} and the stability
bound~\cite[(2.5)]{OAI281} from the proof of~\cite[Lemma~2.1]{OAI281}; the statements of~\cite[Lemmas~2.1, 2.2
and~6.1 and Proposition~5.1]{OAI281}; and the estimate~\cite[(6.5)]{OAI281}, which is proved inside the proof
of~\cite[Lemma~6.3]{OAI281}. Corollary~\ref{cor:regularity} also uses identities and a fixed-time coercivity bound
from the proof of~\cite[Corollary~6.4]{OAI281}. These proof-internal steps use neither the minimality of $\gamma$ nor
the linear term of the functional, so they apply to the time-changed problem below.

\subsection{Results at positive temperature}\label{sec:results-T}

Condition~\eqref{eq:C3} is unchanged when $\xi$ is replaced by $\beta^2\xi$, so it is a condition on the mixture
alone. At every positive temperature it makes the support an interval $[0,q_\beta]$, possibly $\{0\}$, and it
locates the replica-symmetric phase exactly. Here $\mu_\beta$, $\Phi_\mu$, $X=X^\mu$ and $\Gamma_\mu$ are as in~\eqref{eq:parisi-pde-T}--\eqref{eq:X-T}.

\begin{theorem}[interval support at positive temperature]\label{thm:positive}
Let $\xi$ be a mixed even covariance satisfying~\eqref{eq:C3}, let $\beta>0$, and put $q_\beta=\max\supp\mu_\beta$.
\begin{enumerate}
\item[(i)] $q_\beta<1$ and $\supp\mu_\beta=[0,q_\beta]$.
\item[(ii)] $\mu_\beta=\delta_0$ if and only if $\beta^2\xi''(0)\le1$.
\item[(iii)] If $\beta^2\xi''(0)>1$, then $0<q_\beta<1$, $\mu_\beta(\{0\})=0$, the distribution function
$\alpha_{\mu_\beta}$ belongs to $C^\infty([0,q_\beta))$, and, with $X=X^{\mu_\beta}$,
\[
\E[\partial_x\Phi_{\mu_\beta}(t,X_t)^2]=t,\qquad\beta^2\xi''(t)\,\E[\partial_x^2\Phi_{\mu_\beta}(t,X_t)^2]=1,
\qquad0\le t\le q_\beta.
\]
\end{enumerate}
\end{theorem}

So when $\beta^2\xi''(0)>1$ the Parisi measure is $\rho(t)\,\dd t$ on $[0,q_\beta)$, with
$\rho=\alpha_{\mu_\beta}'\in C^\infty([0,q_\beta))$, plus an atom of mass $1-\alpha_{\mu_\beta}(q_\beta-)\ge0$ at
$q_\beta$. In particular $0$ is an accumulation point of $\supp\mu_\beta$, which is the hypothesis~(H)
of~\cite[\S1.2]{Pei2610}. The critical inverse temperature is $\xi''(0)^{-1/2}$. The direction ``only if'' of~(ii)
holds for every even mixture~\cite[Remark~1]{C17}, but ``if'' needs a hypothesis: without a $2$-spin term,
$\beta^2\xi''(0)=0$, while $\mu_\beta\ne\delta_0$ at large $\beta$~\cite[Theorem~3]{AC15}. We do not
prove that $\rho>0$ on $(0,q_\beta)$, that $q_\beta\to0$ as $\beta$ decreases to $\xi''(0)^{-1/2}$, or that the atom at
$q_\beta$ is positive (Section~\ref{sec:discussion}).

Theorem~\ref{thm:positive} rests on the next two results, which hold for every even mixture, together with the contact
conditions, two results of Chen~\cite[Remark~1 and Theorem~2]{C17} (Proposition~\ref{prop:rs}) and the regularity
theorem~\cite[Theorem~2(ii)]{AC15} (Section~\ref{sec:positive}). The first is the positive-temperature form of
Theorem~\ref{thm:general}(i) and~(iii).

\begin{theorem}[general even mixtures at positive temperature]\label{thm:positive-general}
Let $\xi$ be a mixed even covariance and $\beta>0$.
\begin{enumerate}
\item[(i)] $0\in\supp\mu_\beta$.
\item[(ii)] If $0\le a<b$ are points of $\supp\mu_\beta$ with $\mu_\beta((a,b))=0$, then $\xi''\xi''''-3(\xi''')^2$ takes
a negative value somewhere in $(a,b)$. Equivalently, no gap of $\supp\mu_\beta$ lies inside an interval on which
$\xi''\xi''''\ge3(\xi''')^2$.
\end{enumerate}
\end{theorem}

Part~(i) is due to Auffinger and Chen~\cite[Theorem~1(i)]{AC15}; Proposition~\ref{prop:initial-T} is their argument,
written after the change of time of Section~\ref{sec:ideas}. The second is an identity at the origin, valid for every order parameter. It turns an interval of support at $0$
into a strict inequality for the $2$-spin coefficient.

\begin{proposition}[an identity at the origin]\label{prop:marginality-intro}
Let $\xi$ be a mixed even covariance and $\beta>0$. For every $\mu\in\PM$,
\begin{equation}\label{eq:marginality}
\partial_x^2\Phi_\mu(0,0)=1-\int_0^1\bigl(1-\alpha_\mu(t)\bigr)\,\Gamma_\mu'(t)\,\dd t.
\end{equation}
Consequently, if $\xi''(0)>0$ and $[0,\tau]\subset\supp\mu_\beta$ for some $\tau>0$, then
$\beta^2\xi''(0)\,\partial_x^2\Phi_{\mu_\beta}(0,0)^2=1$ with $0<\partial_x^2\Phi_{\mu_\beta}(0,0)<1$, so
$\beta^2\xi''(0)>1$, and $\mu_\beta(\{0\})=0$.
\end{proposition}

Theorems~\ref{thm:positive} and~\ref{thm:positive-general}(ii) also rest on~\cite{OAI281}, through one input: for the SK
model at every inverse temperature, the derivative of $\Gamma_\mu$ is strictly convex on every interval where the order
parameter is a positive constant (Proposition~\ref{prop:sk-curvature}). Its proof, in Appendix~\ref{app:curvature},
extends to every order parameter the finite-step coercivity inequality of~\cite[Section~3 and
Proposition~4.2]{OAI281}, in its equal-step form with the constant $1/1000$. Theorem~\ref{thm:positive-general}(i) and
Proposition~\ref{prop:marginality-intro} do not depend on~\cite{OAI281}.

\subsection{An example, and the spherical condition}\label{sec:example}

For $\xi(t)=at^2+bt^4$ with $a>0$ and $b\ge0$ (so $a=c_2^2$, $b=c_4^2$) we have $\xi''=2a+12bt^2$, $\xi'''=24bt$ and
$\xi''''=24b$, so
\[
\xi''\xi''''-3(\xi''')^2=48ab-1440\,b^2t^2.
\]
Thus~\eqref{eq:C3} holds if and only if $a\ge30b$. In particular $\xi(t)=t^2/2+\varepsilon t^4$ with $\varepsilon\ge0$
satisfies~\eqref{eq:C3} if and only if $\varepsilon\le1/60$, and Theorem~\ref{thm:main} and
Corollaries~\ref{cor:regularity}--\ref{cor:eams} hold for these mixtures. So does Theorem~\ref{thm:positive}: since
$\xi''(0)=1$, for $0\le\varepsilon\le1/60$ the Parisi measure $\mu_\beta$ is $\delta_0$ when $\beta\le1$, and when
$\beta>1$ it has support $[0,q_\beta]$ with $0<q_\beta<1$ and no atom at $0$. At the other extreme, every mixture
without a $2$-spin term, for instance the pure $2p$-spin model with $p\ge2$, falls under
Theorem~\ref{thm:general}(iv): its zero-temperature Parisi measure has an atom at $0$ followed by a gap.

The spherical condition, concavity of $(\xi'')^{-1/2}$, is (C$_{3/2}$). For $at^2+bt^4$,
$\xi''\xi''''-\tfrac32(\xi''')^2=48ab-576\,b^2t^2$, so the spherical condition reads $a\ge12b$, against $a\ge30b$
for~\eqref{eq:C3}. Both are members of the family ``$(\xi'')^{-\alpha}$ is concave'', with $\alpha=1/2$ for
spherical spins and $\alpha=2$ here; since (C$_\kappa$) becomes stronger as $\kappa$ grows, our hypothesis is
strictly stronger than the spherical one. Whether (C$_{3/2}$) suffices for full support in the Ising model is open
(Section~\ref{sec:discussion}).

\subsection{Idea of the proof}\label{sec:ideas}

\emph{The time change.} Put $S=\xi'(1)$ and $u=\xi'(t)/S$. Jagannath and Tobasco~\cite[\S2]{JT16} observed that the
change of time $t\mapsto\frac12(\xi'(1)-\xi'(t))$ reduces the Parisi equation of a general mixture to one with
constant diffusion coefficient. At zero temperature, with $\hat\gamma(u)=\sqrt S\,\gamma(t)$ and
$\Phi(u,y)=\Psi_\gamma(t,\sqrt Sy)/\sqrt S$, equation~\eqref{eq:parisi-pde} becomes the SK equation in the
normalization $\xi=t^2/2$ of~\cite{OAI281},
\[
\partial_u\Phi=-\tfrac12\bigl(\partial_y^2\Phi+\hat\gamma(u)(\partial_y\Phi)^2\bigr),\qquad\Phi(1,y)=|y|,
\]
and the functional becomes
\[
\Pc_\xi(\gamma)=\sqrt S\Bigl(\Phi(0,0)-\frac12\int_0^1w(u)\,\hat\gamma(u)\,\dd u\Bigr),\qquad w(u)=(\xi')^{-1}(Su)
\]
(Lemmas~\ref{lem:identification}--\ref{lem:bijection}). For SK, $w(u)=u$. So the mixture enters only through the
weight $w$ in the linear term, and every PDE statement of~\cite{OAI281} applies to $\hat\gamma$ unchanged. In
particular~\cite[Proposition~5.1]{OAI281} is a statement about the equation and its controlled diffusion for an
arbitrary order parameter; it does not use the contact identities of the SK minimizer, so the remark
in~\cite[\S1]{OAI281} that the constant value of $\xi''$ enters its curvature identities is met exactly by the time
change.

\emph{Contact.} Let $Y$ be the controlled diffusion of the transformed problem and
$\qh(u)=\E[\partial_y\Phi(u,Y_u)^2]$. The first variation of the transformed functional in a direction $\eta$ is
$\frac12\int\eta(\qh-w)$, so at a minimizer $G(s)=\int_s^1(\qh-w)$ is nonnegative and vanishes on the support. At a
support point $s\in(0,1)$ this gives $\qh(s)=w(s)$ and $\qh'(s)\le w'(s)$ (Lemma~\ref{lem:contact}).

\emph{Gaps.} Let $(a,b)$ be a gap of the support with $a,b$ in the support. On it the transformed order parameter is
a positive constant, and~\cite[Proposition~5.1]{OAI281} makes $\qh'$ strictly convex. By Lemma~\ref{lem:weight},
\[
w'''(u)=\frac{S^3\bigl(3\xi'''(t)^2-\xi''(t)\xi''''(t)\bigr)}{\xi''(t)^5},\qquad t=w(u),
\]
so~\eqref{eq:C3} says that $w'$ is concave. Then $D=w'-\qh'$ is strictly concave on $(a,b)$ and nonnegative at $a$
and $b$, hence positive inside. But $\int_a^bD=[w-\qh]_a^b=0$ by contact at both endpoints
(Figure~\ref{fig:gap}). For SK, $w'\equiv1$ and this is the argument of~\cite{OAI281}. An initial gap $[0,b)$ needs
no hypothesis: there the order parameter vanishes, $\qh'$ is strictly increasing~\cite[Proposition~5.1]{OAI281},
and $w'$ is nonincreasing because $\xi'''\ge0$. A terminal plateau is excluded by the boundary-layer estimate
$1-\qh(u)\ge C\sqrt{1-u}$ of~\cite[(6.5)]{OAI281}, since $1-w(u)=O(1-u)$.

\emph{Without a $2$-spin term.} If $\xi''(0)=0$, then $w'(0+)=\infty$ while $\qh'(0)<\infty$, so contact
$\qh(s)=w(s)$ cannot hold along support points $s\downarrow0$. Combined with $0\in\Sg_\gamma$ this gives the atom
and the gap.

In the proof of full support, the hypothesis~\eqref{eq:C3} is used only in the interior-gap step: through the sign
of $w'''$, and, when the gap begins at $0$, through $\xi''(0)>0$ (Lemma~\ref{lem:two-spin}). The argument uses only
the sign of $\qh'''$, and on an interval where $w'''>0$ that information is consistent with a gap
(Section~\ref{sec:discussion}). Figure~\ref{fig:roadmap} shows how the zero-temperature results are assembled.

\emph{Positive temperature.} The time change needs no spatial rescaling at positive temperature. With $u=\xi'(t)/S$
and $\hat\mu=(w^{-1})_\#\mu$, the solution of~\eqref{eq:parisi-pde-T} becomes the solution of the same equation for
the covariance $\frac12Su^2$ at the same inverse temperature $\beta$, that is, of the SK model at inverse temperature
$\beta\sqrt S$, with the same terminal datum $\log\cosh x$ and horizon $1$; and $\Gamma_\mu\circ w$ becomes the
corresponding function $\Gh$ of the SK problem (Lemma~\ref{lem:clock-T}). Contact, $\Gh=w$ and $\Gh'\le w'$ on the
support, now comes from the characterization of Parisi measures by Chen~\cite[Proposition~1]{C17} and by Jagannath
and Tobasco~\cite[Proposition~1.1]{JT17}. The convexity input is the positive-temperature curvature inequality for SK
(Proposition~\ref{prop:sk-curvature}): $\Gh'$ is strictly convex on every interval where the order parameter is a
positive constant, and strictly increasing where it vanishes. The argument of Figure~\ref{fig:gap}
then runs unchanged, and no terminal plateau has to be excluded, because the support stays below~$1$. For the
replica-symmetric criterion, $\delta_0$ has the single plateau $(0,1)$, of height $1$. Under~\eqref{eq:C3} the
same convexity makes $w'-\Gh_{\delta_0}'$ concave, and nonnegative at $0$ when $\beta^2\xi''(0)\le1$; with
$\Gh_{\delta_0}(1)<1$ this forces $\Gamma_{\delta_0}(t)\le t$, and Chen's criterion~\cite[Theorem~2]{C17} shows
that $\delta_0$ is the Parisi measure. Conversely, when the support is an interval $[0,q_\beta]$ with $q_\beta>0$,
contact gives $\Gamma_{\mu_\beta}'=1$ there, and the identity~\eqref{eq:marginality} gives $\beta^2\xi''(0)>1$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
  \fill[black!12] plot[domain=0:6,samples=60] (\x,{2.6-0.025*\x*\x})
     -- plot[domain=6:0,samples=60] (\x,{2.3-0.6*\x+0.08*\x*\x}) -- cycle;
  \draw[->] (-0.6,0) -- (6.9,0) node[right] {$u$};
  \draw[->] (-0.6,0) -- (-0.6,3.25);
  \draw[very thick] plot[domain=-0.3:6.3,samples=60] (\x,{2.6-0.025*\x*\x});
  \draw[very thick,densely dashed] plot[domain=0:6,samples=60] (\x,{2.3-0.6*\x+0.08*\x*\x});
  \draw[dotted] (0,0) -- (0,2.6);
  \draw[dotted] (6,0) -- (6,1.7);
  \fill (0,2.6) circle (1.5pt); \fill (0,2.3) circle (1.5pt);
  \fill (6,1.7) circle (1.5pt); \fill (6,1.58) circle (1.5pt);
  \node[below] at (0,0) {$a$};
  \node[below] at (6,0) {$b$};
  \node[above] at (3.3,2.38) {$w'$, concave under (C$_3$)};
  \node[below] at (3.7,1.12) {$\hat q'$, strictly convex};
  \node at (2.9,1.85) {$\int_a^b(w'-\hat q')>0$};
\end{tikzpicture}
\caption{The interior-gap step (Proposition~\ref{prop:interior}). On a gap $(a,b)$ of the support the transformed
order parameter is a positive constant, so $\hat q'$ (dashed) is strictly convex~\cite[Proposition~5.1]{OAI281};
under~\eqref{eq:C3} the derivative $w'$ of the weight (solid) is concave. Contact at the endpoints gives
$\hat q'\le w'$ at $a$ and $b$, hence $\hat q'<w'$ on $(a,b)$, and the shaded area is positive. Contact also gives
$\hat q=w$ at $a$ and $b$, so the area $\int_a^b(w'-\hat q')=[w-\hat q]_a^b$ is zero. For SK, $w'\equiv1$, which
is~\cite[Figure~1]{OAI281}.}
\label{fig:gap}
\end{figure}

\begin{figure}[tp]
\centering
\newcommand*{\rmloc}[1]{\\[1pt]{\tiny\color{black!75}#1}}%
\begin{NoHyper}%
\begin{tikzpicture}[
  x=1cm, y=1cm, font=\scriptsize,
  >={Stealth[length=1.5mm,width=1.1mm]},
  thmlook/.style={fill=black!80, draw=black, line width=0.8pt},
  ourslook/.style={rounded corners=1.3mm, fill=black!16, draw=black, line width=0.6pt},
  knownlook/.style={fill=white, draw=black, line width=0.4pt},
  redolook/.style={fill=white, draw=black, line width=0.45pt,
    path picture={\draw[black, line width=0.45pt]
      ([shift={(1.6pt,1.6pt)}]path picture bounding box.south west) rectangle
      ([shift={(-1.6pt,-1.6pt)}]path picture bounding box.north east);}},
  toollook/.style={rounded rectangle, fill=black!9, draw=black, line width=0.6pt},
  box/.style={rectangle, align=flush center, text width=2.2cm, inner xsep=1.2pt, inner ysep=1.5pt,
    minimum height=0.9cm},
  thm/.style={box, thmlook, text=white, font=\scriptsize\bfseries},
  ours/.style={box, ourslook},
  known/.style={box, knownlook},
  redo/.style={box, redolook, inner xsep=2.6pt, inner ysep=2.8pt},
  tool/.style={toollook, align=flush center, inner sep=2.5pt, minimum height=0.55cm},
  sw/.style={rectangle, minimum width=0.5cm, minimum height=0.3cm, inner sep=0pt},
  lg/.style={anchor=west, inner sep=2pt, text height=1.6ex, text depth=0.3ex},
  use/.style={->, line width=0.5pt, draw=black!80},
  band/.style={->, line width=0.9pt, draw=black!45},
]
\node[thm, text width=6.5cm] (T2) at (4.05,0) {Theorem~\ref{thm:general}: general even mixtures\\ (i) $0\in\Sg_\gamma$\quad (ii) no terminal plateau\\ (iii) local gap exclusion\\ (iv) atom and gap if $c_2=0$};
\node[thm, text width=2.6cm] (T1) at (9.85,0) {Theorem~\ref{thm:main}\\ full support\\ under (C$_3$)};
\node[thm, text width=4.0cm] (T3) at (14.2,0) {Corollaries~\ref{cor:regularity} and~\ref{cor:eams}\\ smooth positive density;\\ no overlap gap};
\draw[use] (T2.east |- 9.85,0) -- (T1.west);
\draw[use] (T1.east) -- (T3.west);
\node[redo] (P41) at (1.3,-2.15) {No initial gap\rmloc{\cite[\S3.2]{CHL}; here Prop.~\ref{prop:initial}}};
\node[ours] (P42) at (4.05,-2.15) {No interior gap\\ where $w'''\le0$\rmloc{Prop.~\ref{prop:interior}}};
\node[redo] (L33) at (6.85,-2.15) {No terminal\\ plateau\rmloc{\cite[Rem.~7]{ACZ}; here Lem.~\ref{lem:plateau}}};
\node[ours, text width=1.8cm] (L43) at (9.85,-2.15) {(C$_3$) forces\\ $\xi''(0)>0$\rmloc{Lem.~\ref{lem:two-spin}}};
\node[redo, text width=2.0cm] (C64) at (12.85,-2.15) {Moment formula\\ for $\gamma$ and $\gamma'$\rmloc{\cite[Cor.~6.4]{OAI281}; here \S\ref{sec:regularity}}};
\node[known, text width=1.95cm] (EA) at (15.3,-2.15) {Message passing\\ under no gap\rmloc{\cite[Cor.~2.2]{EAMS}}};
\draw[use] (P41) -- (P41 |- T2.south);
\draw[use] (P42) -- (P42 |- T2.south);
\draw[use] (L33) -- (L33 |- T2.south);
\draw[use] (L43) -- (T1);
\draw[use] (C64) -- (C64 |- T3.south);
\draw[use] (EA) -- (EA |- T3.south);
\node[known, text width=2.4cm] (K51) at (2.67,-4.25) {$\hat q'$ strictly convex\\ on constant intervals\rmloc{\cite[Prop.~5.1]{OAI281}}};
\node[known, text width=1.7cm] (K65) at (6.5,-4.25) {Boundary layer\\ near $u=1$\rmloc{\cite[(6.5)]{OAI281}}};
\draw[use] (1.75,-4.25 |- K51.north) -- (1.75,-4.25 |- P41.south);
\draw[use] (3.6,-4.25 |- K51.north) -- (3.6,-4.25 |- P42.south);
\draw[use] (K65.north -| 6.5,0) -- (6.5,0 |- L33.south);
\node[redo, text width=7.6cm, minimum height=0.75cm] (CT) at (4.05,-5.95) {Contact with weight $w$:\\ $\hat q=w$ and $\hat q'\le w'$ on the support\rmloc{\cite[Lems.~6.1--6.2]{OAI281}; here Lems.~\ref{lem:first-variation}--\ref{lem:contact}}};
\draw[use] (0.45,0 |- CT.north) -- (0.45,0 |- P41.south);
\draw[use] (4.95,0 |- CT.north) -- (4.95,0 |- P42.south);
\draw[use] (7.75,0 |- CT.north) -- (7.75,0 |- L33.south);
\node[tool, text width=15.6cm] (TC) at (8.2,-7.4) {Time change $u=\xi'(t)/\xi'(1)$: the mixed equation becomes the SK equation of~\cite{OAI281},\\ with weight $w=(\xi')^{-1}(\xi'(1)\,\cdot)$ in the linear term (Section~\ref{sec:prelim}; \cite[\S2]{JT16})};
\draw[band] (4.05,0 |- TC.north) -- (4.05,0 |- CT.south);
\draw[band] (11.0,0 |- TC.north) -- (11.0,0 |- T1.south);
\draw[band] (12.85,0 |- TC.north) -- (12.85,0 |- C64.south);
\node[sw, thmlook]  (g1) at (0.45,-8.45) {}; \node[lg] at (g1.east) {main result};
\node[sw, ourslook, rounded corners=0.6mm] (g2) at (3.2,-8.45) {}; \node[lg] at (g2.east) {our ingredient};
\node[sw, knownlook] (g4) at (6.0,-8.45) {}; \node[lg] at (g4.east) {existing result};
\node[sw, redolook]  (g5) at (8.8,-8.45) {}; \node[lg] at (g5.east) {existing result, adapted};
\node[sw, toollook, minimum width=0.8cm] (g3) at (13.0,-8.45) {}; \node[lg] at (g3.east) {shared technique};
\draw[use]  (0.20,-8.95) -- (0.70,-8.95) node[lg] {used in the proof of};
\draw[band] (6.0,-8.95) -- (6.8,-8.95) node[lg] {technique used in the column};
\end{tikzpicture}%
\end{NoHyper}
\caption{How the zero-temperature results are proved. A solid arrow means that its source is used in the proof of
its target; only the main dependencies are drawn, and Theorem~\ref{thm:general}(iv) uses the contact lemma directly.
Box styles give provenance and grey labels give sources and where each item is proved. Every step above the band is
carried out for the time-changed problem. The adapted results are listed in Section~\ref{sec:earlier}. At positive
temperature the same scheme proves Theorems~\ref{thm:positive-general} and~\ref{thm:positive}
(Section~\ref{sec:positive}), with Proposition~\ref{prop:inputs-T}(c)--(d) in place of the contact lemma and
of~\cite[Prop.~5.1]{OAI281}, and Lemma~\ref{lem:contact-T}(iv) in place of the terminal-plateau step.}
\label{fig:roadmap}
\end{figure}

\subsection{Relation to earlier work}\label{sec:earlier}

Theorem~\ref{thm:general}(i) is due to Chen, Handschy and Lerman~\cite[\S3.2]{CHL}: they show that the smallest
point $q_h$ of the support vanishes when $h=0$. Proposition~\ref{prop:initial} is a short alternative proof; it is
the zero-temperature form of the argument of Auffinger and Chen for $0\in\supp\mu_\beta$ at positive
temperature~\cite[Theorem~1(i)]{AC15}, which uses strict convexity on an initial gap, here supplied by the case
$c=0$ of~\cite[Proposition~5.1]{OAI281}, and for SK it is the initial-gap step of~\cite[proof of
Theorem~1.1]{OAI281}. Theorem~\ref{thm:general}(ii) was stated by Auffinger, Chen and
Zeng~\cite[Remark~7]{ACZ} for every mixture and field, with the details omitted; \cite[Lemma~6.3]{OAI281} gives a
detailed proof for SK, and Lemma~\ref{lem:plateau} transfers it. Theorem~\ref{thm:general}(iv) is the
zero-temperature analogue of~\cite[Theorem~1(ii)]{AC15}, which shows at positive temperature and zero field that
$\mu_\beta([0,q_*))=\mu_\beta(\{0\})$ when $\beta^2\xi''(0)<1$, where $\beta^2\xi''(q_*)=1$; our proof is the
zero-temperature form of their mean-value argument. For SK, Theorem~\ref{thm:main} is~\cite[Theorem~1.3]{HBC}
and~\cite[Theorem~1.1]{OAI281}; Corollary~\ref{cor:regularity} is~\cite[Corollary~6.4]{OAI281}, whose smoothness and
$\gamma(0)=0$ are also in~\cite[Theorem~1.3]{HBC}; and Corollary~\ref{cor:eams} is noted in~\cite[\S1]{HBC}
and~\cite[Corollary~7.3]{OAI281}. We are not aware of earlier results of the type of Theorem~\ref{thm:general}(iii),
or of Theorem~\ref{thm:main} and its corollaries for any mixture other than SK.

The contact conditions go back to Jagannath and Tobasco at positive temperature~\cite[Proposition~1.1 and
Corollary~3.6]{JT17} and to Chen, Handschy and Lerman at zero temperature~\cite[Propositions~3--4]{CHL}; we use the
form of~\cite[Lemmas~6.1--6.2]{OAI281}, in which mass can be added to or removed from $\mu_\gamma$ without a
normalization constraint. The time change is that of~\cite[\S2]{JT16}.

\emph{Adapted results.} Lemmas~\ref{lem:first-variation}--\ref{lem:contact} adapt~\cite[Lemmas~6.1--6.2]{OAI281} to
the weight $w$. Lemma~\ref{lem:plateau} proves the statement of~\cite[Remark~7]{ACZ} for even mixtures at zero
field, by transferring the estimate~\cite[(6.5)]{OAI281}. Proposition~\ref{prop:initial} re-proves~\cite[\S3.2]{CHL}.
Section~\ref{sec:regularity} adapts~\cite[Corollary~6.4]{OAI281}, adding the term $w''$ to its moment formula.

\emph{Positive temperature.} Theorem~\ref{thm:positive-general}(i) is due to Auffinger and Chen~\cite[Theorem~1(i)]{AC15};
Proposition~\ref{prop:initial-T} is the argument of~\cite[proof of Theorem~1(i)]{AC15}, written in the time $u$, with
the contact conditions of Proposition~\ref{prop:inputs-T}(c). Theorem~\ref{thm:positive-general}(ii) is the
positive-temperature form of Theorem~\ref{thm:general}(iii). The direction ``only if'' of
Theorem~\ref{thm:positive}(ii) is~\cite[Remark~1]{C17} at $q=0$, and for every mixture replica symmetry holds when
$\beta^2\xi''(1)\le1$~\cite[Lemma~4.3]{JT17}. Under~\eqref{eq:C3}, Theorem~\ref{thm:positive}(ii)
strengthens~\cite[Theorem~1(ii)]{AC15}, recalled above, to $\mu_\beta=\delta_0$, also when $\beta^2\xi''(0)=1$.
Smoothness of the distribution function on an interval of support is~\cite[Theorem~2(ii)]{AC15}. For SK,
$\xi(t)=t^2/2$, Theorem~\ref{thm:positive} recovers the interval $[0,q_\beta]$ of Lopatto's
theorem~\cite[Theorem~1.1]{Lopatto} and the replica-symmetric regime $\beta\le1$ of~\cite[Remark~2]{C17}. For other
mixtures, interval support was known for covariances close to the critical SK covariance: if $\beta^2\xi''(0)>1$ and
$\beta^2\xi$ is close enough to $t^2/2$ in $C^4([0,1])$, then $\supp\mu_\beta=[0,v]$ for some
$v>0$~\cite[Proposition~8.4(b)]{Pei2610}. When $0$ is an accumulation point of $\supp\mu_\beta$,
\cite[Theorem~4(b)]{Pei2610} gives $\beta^2\xi''(0)\,\partial_x^2\Phi_{\mu_\beta}(0,0)^2=1$, hence
$\beta^2\xi''(0)\ge1$, and, for even mixtures, $\mu_\beta(\{0\})=0$; Proposition~\ref{prop:marginality-intro} recovers
these when the support contains an interval $[0,\tau]$ and makes the inequality strict. We are not aware of earlier
interval-support results at positive temperature for mixtures other than SK outside this near-critical regime.

At positive temperature we use the contact conditions in the form of~\cite[Proposition~1]{C17}
and~\cite[Proposition~1.1]{JT17}, the regularity of the Parisi equation and the derivative formulas
of~\cite[Propositions~1--3]{AC15}, the criterion~\cite[Theorem~2]{C17}, and the curvature inequality of
Proposition~\ref{prop:sk-curvature}. The identity~\eqref{eq:marginality} comes from the It\^o computation
of~\cite[Lemma~2]{AC15}. The preprint~\cite{Pei2610} is by the author of the present paper and has not been refereed.
Besides the comparisons above, we use from it only the reading of the results of~\cite{AC15} along the
diffusion~\eqref{eq:X-T}~\cite[Section~4]{Pei2610} and the formulas for the second and third derivatives of
$\Gamma_\mu$ on an interval without mass~\cite[Lemma~4.2(c)]{Pei2610}; both are short consequences of Girsanov's theorem and It\^o's
formula, and we recall the arguments where they are used (Section~\ref{sec:positive} and
Appendix~\ref{app:curvature}).

\section{Preliminaries: the Sherrington--Kirkpatrick equation and the time change}\label{sec:prelim}

\begin{remark}[existence of a minimizer]\label{rem:existence}
\cite[Lemma~2]{AC17} gives $\lim_NN^{-1}\max H_N\le\inf_\U\Pc_\xi$. The last display of the proof
of~\cite[Lemma~3]{AC17} gives the reverse inequality with $\Pc_\xi(\gamma_0)$ on the right, where $\gamma_0$ is the
right-continuous version of a Helly limit of rescaled positive-temperature Parisi measures. By~\cite[(15)]{AC17},
$\gamma_0$ is locally bounded on $[0,1)$, and $\int\gamma_0\xi''<\infty$ by Fatou's lemma applied
to~\cite[(17)]{AC17}. Since $\xi''\ge\xi''(1/2)>0$ on $[1/2,1)$, $\gamma_0\in\U$, so $\gamma_0$ is a minimizer. The
same attribution appears in~\cite[p.~8]{CHL}, \cite[footnote~1]{EAMS} and~\cite[Remark~8]{ACZ}.
\end{remark}

\subsection{Inputs from the SK analysis}

For $\zeta\in\U$ let $\Phi_\zeta:[0,1]\times\R\to\R$ be the solution of
\begin{equation}\label{eq:sk-pde}
\partial_u\Phi=-\tfrac12\bigl(\partial_y^2\Phi+\zeta(u)(\partial_y\Phi)^2\bigr),\qquad\Phi(1,y)=|y|,
\end{equation}
as constructed in~\cite[(1.1)--(1.2) and \S2]{OAI281}. For a finite step function $\zeta$ and a smooth terminal
datum, backward evolution across an interval $[u_1,u_2)$ on which $\zeta=c$ is
\begin{equation}\label{eq:cole-hopf}
\Phi(u,y)=
\begin{cases}
c^{-1}\log\E\exp\bigl(c\,\Phi(u_2,y+\sqrt{u_2-u}\,Z)\bigr), & c>0,\\[2pt]
\E\,\Phi(u_2,y+\sqrt{u_2-u}\,Z), & c=0,
\end{cases}
\end{equation}
with $Z$ standard Gaussian~\cite[(2.3)]{OAI281}. These solutions satisfy
$\|\Phi_{\zeta,\psi}-\Phi_{\zeta',\psi'}\|_\infty\le\|\psi-\psi'\|_\infty+\frac32\|\zeta-\zeta'\|_{L^1}$ for
terminal data $\psi,\psi'$~\cite[(2.5)]{OAI281}, and this bound defines $\Phi_\zeta$ for every $\zeta\in\U$, with
terminal datum $|y|$, as a uniform limit of solutions with step coefficients and terminal data
$M^{-1}\log(2\cosh My)$. The SK functional of~\cite{OAI281} is $\Phi_\zeta(0,0)-\frac12\int_0^1u\zeta(u)\,\dd u$.

\begin{proposition}[inputs from~\cite{OAI281}]\label{prop:inputs}
Let $\zeta\in\U$.
\begin{enumerate}
\item[(a)] \cite[Lemma~2.1]{OAI281} $\Phi_\zeta$ is even, convex and $1$-Lipschitz in $y$. For every $k\ge1$ and
$T<1$, $\partial_y^k\Phi_\zeta$ is bounded and jointly continuous on $[0,T]\times\R$, uniformly over coefficients with
bounded $L^1$ norms, and if $\zeta_n\to\zeta$ in $L^1(0,1)$ then $\partial_y^k\Phi_{\zeta_n}\to\partial_y^k\Phi_\zeta$
uniformly on $[0,T]\times\R$.
\item[(b)] \cite[Lemma~2.2]{OAI281} The equation $\dd Y_u=\zeta(u)\,\partial_y\Phi_\zeta(u,Y_u)\,\dd u+\dd B_u$,
$Y_0=0$, has a unique strong solution on $[0,1]$. The function $q_\zeta(u)=\E[\partial_y\Phi_\zeta(u,Y_u)^2]$
belongs to $C^1[0,1)$, $q_\zeta(0)=0$, and $q_\zeta'(u)=\E[\partial_y^2\Phi_\zeta(u,Y_u)^2]$. By (a),
$0\le q_\zeta\le1$.
\item[(c)] \cite[Proposition~5.1]{OAI281} Suppose that $\zeta=c$ on an open interval $I\subset(0,1)$. If $c>0$, then
$q_\zeta'$ is strictly convex on $I$; more precisely, with $v=c\,\partial_y^2\Phi_\zeta$,
\[
q_\zeta'''(u)\ge\frac1{1000c^2}\,\E\,v(u,Y_u)^4>0,\qquad u\in I.
\]
If $c=0$, then $q_\zeta'$ is strictly increasing on $I$.
\end{enumerate}
\end{proposition}

In~\cite{OAI281} these are stated with $(t,x)$ in place of $(u,y)$. They concern the equation~\eqref{eq:sk-pde} and
its diffusion for an arbitrary $\zeta\in\U$; none involves minimality or the functional.

\subsection{The weight}

Let $S=\xi'(1)>0$ and $h=(\xi')^{-1}:[0,S]\to[0,1]$, and define the weight
\[
w(u)=h(Su),\qquad u\in[0,1].
\]

\begin{lemma}[the weight]\label{lem:weight}
$w:[0,1]\to[0,1]$ is a continuous increasing bijection with $w(0)=0$ and $w(1)=1$, and it is $C^\infty$ on $(0,1]$.
With $t=w(u)$,
\[
w'(u)=\frac S{\xi''(t)}>0,\qquad w''(u)=-\frac{S^2\xi'''(t)}{\xi''(t)^3}\le0,\qquad
w'''(u)=\frac{S^3\bigl(3\xi'''(t)^2-\xi''(t)\xi''''(t)\bigr)}{\xi''(t)^5}.
\]
Hence $w$ is concave and $w'$ is nonincreasing on $(0,1]$, and $w'''(u)\le0$ if and only if
$\xi''\xi''''\ge3(\xi''')^2$ at $t=w(u)$; in particular~\eqref{eq:C3} holds if and only if $w'$ is concave on $(0,1]$.
More generally, \eqref{eq:Ck} is equivalent to concavity of $(w')^{\kappa-2}$ for $\kappa>2$, to concavity of
$\log w'$ for $\kappa=2$, and to convexity of $(w')^{\kappa-2}$ for $\kappa<2$; for instance, (C$_{3/2}$) says that
$(w')^{-1/2}$ is convex. If $\xi''(0)>0$, then $w\in C^\infty[0,1]$ and $w''(0)=0$. If $\xi''(0)=0$, then
$w'(0+)=+\infty$, and still $w(u)=\int_0^uw'$.
\end{lemma}

\begin{proof}
By~\eqref{eq:xi-facts}, $\xi'$ is a smooth increasing bijection $[0,1]\to[0,S]$ with smooth inverse away from $t=0$.
Differentiating $h'(s)=1/\xi''(h(s))$ gives $h''=-\xi'''/\xi''^3$ and $h'''=(3\xi'''^2-\xi''\xi'''')/\xi''^5$, and
$w^{(k)}(u)=S^kh^{(k)}(Su)$. For the power family put $\alpha=\kappa-2$; a direct computation gives
\[
\frac{\dd^2}{\dd u^2}(\xi''\circ w)^{-\alpha}=-\alpha S^2\,\xi''^{-\alpha-4}\bigl(\xi''\xi''''-(\alpha+2)\xi'''^2\bigr),
\]
and $(w')^\alpha=S^\alpha(\xi''\circ w)^{-\alpha}$. The logarithmic case is
$(\log w')''=S^2(2\xi'''^2-\xi''\xi'''')/\xi''^4$. If $\xi''(0)>0$, all formulas extend to $u=0$, and
$w''(0)=0$ because $\xi'''(0)=0$. Finally $w$ is absolutely continuous and increasing, so $w(u)=\int_0^uw'$.
\end{proof}

\subsection{The time change}

\begin{lemma}[identification of the equation]\label{lem:identification}
For $\gamma\in\U$ put $\hat\gamma(u)=\sqrt S\,\gamma(w(u))$ and $\tilde\Phi(u,y)=\Psi_\gamma(w(u),\sqrt Sy)/\sqrt S$.
Then $\hat\gamma\in\U$ and $\tilde\Phi=\Phi_{\hat\gamma}$.
\end{lemma}

\begin{proof}
\emph{Step functions.} Suppose $\hat\gamma=m\sqrt S$ on $[u_1,u_2)$, that is $\gamma=m$ on $[w(u_1),w(u_2))$. With
$t=w(u)$ and $t_2=w(u_2)$, the Cole--Hopf solution of~\eqref{eq:parisi-pde} on this interval is
\[
\Psi(t,x)=m^{-1}\log\E\exp\bigl(m\Psi(t_2,x+(\xi'(t_2)-\xi'(t))^{1/2}Z)\bigr)
\]
for $m>0$, and the heat formula for $m=0$. Since $\xi'(t_2)-\xi'(t)=S(u_2-u)$, substituting $x=\sqrt Sy$ gives
\[
\tilde\Phi(u,y)=(m\sqrt S)^{-1}\log\E\exp\bigl(m\sqrt S\,\tilde\Phi(u_2,y+\sqrt{u_2-u}\,Z)\bigr),
\]
which is~\eqref{eq:cole-hopf} with $c=m\sqrt S$. The terminal values agree, since $|\sqrt Sy|/\sqrt S=|y|$.
In~\cite{OAI281}, $\Phi_{\hat\gamma}$ for a step coefficient and terminal datum $|y|$ is the uniform limit of the
solutions with smoothed terminal data; by~\cite[(2.5)]{OAI281} the map from terminal datum to solution is
$1$-Lipschitz in the supremum norm, so this limit is given by the same explicit formulas, and the two constructions
agree.

\emph{General $\gamma\in\U$.} Take nondecreasing step functions $\gamma_n\to\gamma$ in $L^1(\dd t)$. By the bound
of~\cite[Corollary~2]{AC17}, $\Psi_{\gamma_n}\to\Psi_\gamma$ uniformly. Since $\dd u=\xi''(t)\,\dd t/S$,
\[
\|\hat\gamma_n-\hat\gamma\|_{L^1(\dd u)}=S^{-1/2}\int_0^1|\gamma_n-\gamma|\,\xi''\,\dd t\le S^{-1/2}\xi''(1)\|\gamma_n-\gamma\|_{L^1}\to0,
\]
and~\cite[(2.5)]{OAI281} gives $\Phi_{\hat\gamma_n}\to\Phi_{\hat\gamma}$ uniformly. Both sides converge, so
$\tilde\Phi=\Phi_{\hat\gamma}$.

\emph{$\hat\gamma\in\U$.} Nonnegativity, monotonicity and right-continuity are preserved by composition with the
continuous increasing map $w$, and $\int_0^1\hat\gamma\,\dd u=S^{-1/2}\int_0^1\gamma\,\xi''\,\dd t<\infty$.
\end{proof}

\begin{lemma}[bijection and functional identity]\label{lem:bijection}
The map $T:\gamma\mapsto\hat\gamma$ is a bijection of $\U$ onto $\U$, with inverse $\gamma(t)=S^{-1/2}\hat\gamma(\xi'(t)/S)$.
It satisfies $\mu_{\hat\gamma}=\sqrt S\,(w^{-1})_\#\mu_\gamma$, hence $\supp\mu_{\hat\gamma}=w^{-1}(\supp\mu_\gamma)$, and
$\gamma$ is strictly increasing on $[0,1)$ if and only if $\hat\gamma$ is. Moreover $\Pc_\xi(\gamma)=\sqrt S\,\Pw(\hat\gamma)$,
where
\[
\Pw(\zeta)=\Phi_\zeta(0,0)-\frac12\int_0^1w(u)\,\zeta(u)\,\dd u,\qquad\zeta\in\U.
\]
So $\gamma$ minimizes $\Pc_\xi$ over $\U$ if and only if $\hat\gamma$ minimizes $\Pw$ over $\U$.
\end{lemma}

\begin{proof}
For the inverse map, integrability of $\gamma=S^{-1/2}\hat\gamma\circ w^{-1}$ follows from
$\int\gamma\,\dd t=S^{-1/2}\int\hat\gamma\,w'\,\dd u$: on $[0,1/2]$ use $\hat\gamma\le\hat\gamma(1/2)$ and
$\int_0^{1/2}w'\le1$, and on $[1/2,1)$ use $w'\le w'(1/2)$. This holds even if $\xi''(0)=0$. The measure identity
follows from $\mu_{\hat\gamma}([0,u])=\sqrt S\,\mu_\gamma([0,w(u)])$, and $w$ is a homeomorphism of $[0,1)$ onto itself.
For the functional, substituting $t=w(u)$, $\dd t=w'(u)\,\dd u=S\,\dd u/\xi''(t)$ in the linear term gives
$\frac12\int\xi''(t)\,t\,\gamma(t)\,\dd t=\frac12\int S\,w(u)\,\hat\gamma(u)S^{-1/2}\,\dd u=\sqrt S\cdot\frac12\int w\hat\gamma\,\dd u$,
and $\Psi_\gamma(0,0)=\sqrt S\,\Phi_{\hat\gamma}(0,0)$ by Lemma~\ref{lem:identification}.
\end{proof}

\begin{lemma}[diffusions]\label{lem:diffusions}
Let $\gamma\in\U$, $\zeta=\hat\gamma$, let $Y$ be the diffusion of Proposition~\ref{prop:inputs}(b) for $\zeta$, and put
$\qh=q_\zeta$. Then~\eqref{eq:X} has a solution $X$ on $[0,1)$, pathwise unique on every $[0,T]$ with $T<1$, and with
$u=\xi'(t)/S$,
\[
\E[\partial_x\Psi_\gamma(t,X_t)^2]=\qh(u),\qquad\xi''(t)\,\E[\partial_x^2\Psi_\gamma(t,X_t)^2]=\frac{\qh'(u)}{w'(u)},
\qquad0\le t<1.
\]
\end{lemma}

\begin{proof}
Let $B$ be the Brownian motion driving $Y$ and $M_t=\sqrt S\,B_{\xi'(t)/S}$, so that $\langle M\rangle_t=\xi'(t)$. Define
$W_t=\int_0^t\xi''(s)^{-1/2}\,\dd M_s$. Its quadratic variation is $\int_0^t\xi''(s)^{-1}\xi''(s)\,\dd s=t$, finite even
when $\xi''(0)=0$, so $W$ is a Brownian motion by L\'evy's characterization, and $\int_0^t\xi''^{1/2}\,\dd W=M_t$ since
$\langle M\rangle$ does not charge $\{0\}$. Put $X_t=\sqrt S\,Y_{\xi'(t)/S}$. By Lemma~\ref{lem:identification},
$\partial_y\Phi_\zeta(u,y)=\partial_x\Psi_\gamma(w(u),\sqrt Sy)$ and $\zeta(u)=\sqrt S\gamma(w(u))$; with
$\dd u=\xi''(t)\,\dd t/S$ the drift of $X$ is $\sqrt S\,\zeta(u)\,\partial_y\Phi_\zeta(u,Y_u)\,\dd u
=\xi''(t)\gamma(t)\,\partial_x\Psi_\gamma(t,X_t)\,\dd t$, so $X$ solves~\eqref{eq:X}. On $[0,T]$ the drift is Lipschitz in
$x$, because $\gamma\le\gamma(T)$ there and $\partial_x^2\Psi_\gamma(t,x)=\partial_y^2\Phi_\zeta(u,x/\sqrt S)/\sqrt S$ is
bounded by Proposition~\ref{prop:inputs}(a); since the noise is additive, pathwise uniqueness follows from Gronwall's
inequality, and the Yamada--Watanabe theorem fixes the law. Finally $\partial_x\Psi_\gamma(t,X_t)=\partial_y\Phi_\zeta(u,Y_u)$
and $\xi''(t)\,\partial_x^2\Psi_\gamma(t,X_t)^2=\xi''(t)\,\partial_y^2\Phi_\zeta(u,Y_u)^2/S$, which with
Proposition~\ref{prop:inputs}(b) and $w'(u)=S/\xi''(t)$ gives the two identities.
\end{proof}

\section{Variational lemmas with a weight}\label{sec:variational}

Throughout this section $\zeta$ is a minimizer of $\Pw$ over $\U$, $\mu$ is its Stieltjes measure,
$\Sg_\zeta=\supp\mu$ and $\qh=q_\zeta$. The first lemma holds for every $\zeta\in\U$.

\begin{lemma}[first variation]\label{lem:first-variation}
Let $\eta\in L^1(0,1)$ be such that $\zeta+\epsilon\eta\in\U$ for $0\le\epsilon\le\epsilon_0$. Then
\[
\frac{\dd}{\dd\epsilon}\Big|_{\epsilon=0+}\Pw(\zeta+\epsilon\eta)=\frac12\int_0^1\eta(u)\bigl(\qh(u)-w(u)\bigr)\,\dd u.
\]
\end{lemma}

\begin{proof}
\cite[Lemma~6.1]{OAI281}, whose hypotheses are exactly these, gives
$\frac{\dd}{\dd\epsilon}|_{0+}\bigl[\Phi_{\zeta+\epsilon\eta}(0,0)-\frac12\int u(\zeta+\epsilon\eta)\bigr]=\frac12\int\eta(\qh-u)$.
The map $\epsilon\mapsto\frac12\int u(\zeta+\epsilon\eta)$ is affine with finite slope $\frac12\int u\eta$, so
$\frac{\dd}{\dd\epsilon}|_{0+}\Phi_{\zeta+\epsilon\eta}(0,0)=\frac12\int\eta\qh$. Subtracting the affine map
$\epsilon\mapsto\frac12\int w(\zeta+\epsilon\eta)$, with finite slope $\frac12\int w\eta$ since $0\le w\le1$, proves the
claim.
\end{proof}

\begin{lemma}[contact]\label{lem:contact}
Put $G(s)=\int_s^1(\qh-w)\,\dd u$. Then $G\ge0$ on $[0,1)$ and $G=0$ on $\Sg_\zeta$. For $s\in\Sg_\zeta\cap(0,1)$,
\[
\qh(s)=w(s),\qquad\qh'(s)\le w'(s).
\]
If $0\in\Sg_\zeta$ and $\xi''(0)>0$, then also $\qh'(0)\le w'(0)$, with the right derivative.
\end{lemma}

\begin{proof}
This is the proof of~\cite[Lemma~6.2]{OAI281} with $u$ replaced by $w(u)$. For $s<1$ the direction $\eta=\1_{[s,1)}$
is admissible, and minimality with Lemma~\ref{lem:first-variation} gives $G(s)\ge0$. For a compact $K\subset[0,1)$ let
$\nu=\mu|_K$ and $\eta_K(u)=-\nu([0,u])$; then $\zeta+\epsilon\eta_K$ has measure $\mu-\epsilon\nu$ and lies in $\U$ for
$\epsilon\in[0,1]$. Fubini's theorem, justified by $|\qh-w|\le1$ and $\nu(K)<\infty$, gives
$0\le-\frac12\int_KG\,\dd\nu$, so $G=0$ $\mu$-a.e.\ on $K$, and by continuity $G=0$ on $\Sg_\zeta$. On $(0,1)$,
$G\in C^2$ with $G'=w-\qh$ and $G''=w'-\qh'$, by Proposition~\ref{prop:inputs}(b) and Lemma~\ref{lem:weight}. An interior
support point is a minimum of $G$, which gives the two relations. At $0$: $G(0)=0$ and $G'(0)=w(0)-\qh(0)=0$. If
$\xi''(0)>0$, then $G''$ extends continuously to $0$, so $G(h)=\frac12(w'(0)-\qh'(0))h^2+o(h^2)\ge0$.
\end{proof}

\begin{lemma}[no terminal plateau]\label{lem:plateau}
There are no $0\le a<1$ and $c\ge0$ with $\zeta=c$ on $(a,1)$. In particular $\zeta\not\equiv0$.
\end{lemma}

\begin{proof}
Suppose that $\zeta=c$ on $(a,1)$. The proof of~\cite[Lemma~6.3]{OAI281} establishes
\begin{equation}\label{eq:terminal-layer}
1-\qh(u)\ge C\sqrt{1-u}\qquad\text{for all $u$ sufficiently close to }1,
\end{equation}
with some $C>0$; this is~\cite[(6.5)]{OAI281}. Its derivation uses only $\zeta\in\U$, the plateau $\zeta=c$ on
$(a,1)$, the explicit form of $\Phi_\zeta$ there and the diffusion $Y$, and neither minimality nor the linear term.
In outline: fix $s\in(a,1)$; on the plateau, $Y$ has an explicit transition kernel, so for
$\frac12(1+s)\le u<1$ the law of $Y_u$ has a density bounded below by some $m>0$ on
$[-1,1]$~\cite[(6.6)--(6.7)]{OAI281}; for $|y|\le\sqrt{1-u}$, differentiating~\eqref{eq:cole-hopf} at the terminal
layer gives $1-\partial_y\Phi_\zeta(u,y)^2\ge\kappa_0$ for some $\kappa_0>0$; integrating over $|y|\le\sqrt{1-u}$ gives
\eqref{eq:terminal-layer} with $C=2m\kappa_0$.

By Lemma~\ref{lem:weight}, $w'$ is nonincreasing, so for $u\ge1/2$ we have $1-w(u)=\int_u^1w'\le\Lambda(1-u)$ with
$\Lambda=w'(1/2)<\infty$. Hence $\qh-w=(1-w)-(1-\qh)\le\Lambda(1-u)-C\sqrt{1-u}<0$ near $1$, so $G(s)<0$ for $s$ near
$1$, contradicting Lemma~\ref{lem:contact}. Taking $a=0$ and $c=0$ excludes $\zeta\equiv0$.
\end{proof}

\section{Gap exclusion and the proofs of the zero-temperature theorems}\label{sec:gaps}

We keep the notation of Section~\ref{sec:variational}. The only input about the equation beyond the contact
conditions is Proposition~\ref{prop:inputs}(c), applied to $\zeta\in\U$, whose $q$ is $\qh$.

\begin{proposition}[no initial gap]\label{prop:initial}
For every mixed even covariance, $0\in\Sg_\zeta$.
\end{proposition}

\begin{proof}
Suppose $0\notin\Sg_\zeta$. The support is nonempty by Lemma~\ref{lem:plateau} and relatively closed, so
$b=\inf\Sg_\zeta$ satisfies $0<b<1$, $b\in\Sg_\zeta$, $\mu([0,b))=0$ and $\zeta=0$ on $[0,b)$.
Proposition~\ref{prop:inputs}(c) with $I=(0,b)$ and $c=0$ makes $\qh'$ strictly increasing on $(0,b)$, and $w'$ is
nonincreasing by Lemma~\ref{lem:weight}. So $D=w'-\qh'$ is strictly decreasing on $(0,b)$ and continuous on $(0,b]$,
with $D(b)\ge0$ by Lemma~\ref{lem:contact}, since $b\in\Sg_\zeta\cap(0,1)$. Hence $D>0$ on $(0,b)$. On the other hand
$\int_\epsilon^bD=[w-\qh]_\epsilon^b\to\bigl(w(b)-\qh(b)\bigr)-\bigl(w(0)-\qh(0)\bigr)=0$ as $\epsilon\downarrow0$, by contact at
$b$, $w(0)=\qh(0)=0$ and continuity. But $\int_\epsilon^bD$ is positive and nondecreasing as $\epsilon\downarrow0$, so its
limit is positive, a contradiction.
\end{proof}

\begin{proposition}[no interior gap where $w'''\le0$]\label{prop:interior}
Let $0\le a<b<1$ be such that $w'''\le0$ on $(a,b)$ and, if $a=0$, $\xi''(0)>0$. Then it is impossible that
$a,b\in\Sg_\zeta$ and $\mu((a,b))=0$.
\end{proposition}

\begin{proof}
Suppose $a,b\in\Sg_\zeta$ and $\mu((a,b))=0$. Then $\zeta(u)=\mu([0,u])=\mu([0,a])$ for $u\in[a,b)$, so $\zeta=c:=\zeta(a)$
on $[a,b)$. Moreover $c>0$: if $a>0$, then $c\ge\mu((a-\delta,a])>0$ for small $\delta>0$ since $a\in\supp\mu$; if $a=0$,
then $0\in\supp\mu$ and $\mu((0,b))=0$ give $\mu(\{0\})=\mu([0,\delta))>0$.

Put $D=w'-\qh'$. It is continuous on $[a,b]$; at $a=0$ this uses $\xi''(0)>0$. Lemma~\ref{lem:contact} gives $D(a)\ge0$
and $D(b)\ge0$, in its one-sided form when $a=0$. Proposition~\ref{prop:inputs}(c) with $I=(a,b)$ and $c>0$ shows that
$\qh'$ is twice differentiable on $I$ with $\qh'''>0$, so $D''=w'''-\qh'''<0$ on $I$. Let $g=D-\ell$, where $\ell$ is the
chord of $D$ over $[a,b]$. Then $g(a)=g(b)=0$ and $g''<0$ on $(a,b)$; since $g''\ge0$ at an interior minimum point,
$g$ has none, so $g>0$ on $(a,b)$. Hence $D>\ell\ge0$ on $(a,b)$ and $\int_a^bD>0$. But $\int_a^bD=[w-\qh]_a^b=0$ by
contact at $a$ and $b$, a contradiction.
\end{proof}

\begin{lemma}[a $2$-spin component]\label{lem:two-spin}
If~\eqref{eq:Ck} holds on some interval $(0,\delta)$ with $\kappa\ge1$, then $\xi''(0)>0$. In particular~\eqref{eq:C3}
and (C$_{3/2}$) each imply $\xi''(0)>0$.
\end{lemma}

\begin{proof}
Suppose $\xi''(0)=0$, let $2p_0\ge4$ be the lowest degree present in~\eqref{eq:xi}, and put $k=2p_0-2\ge2$. Then
$\xi''=At^k(1+O(t^2))$ with $A>0$, $\xi'''=Akt^{k-1}(1+O(t^2))$ and $\xi''''=Ak(k-1)t^{k-2}(1+O(t^2))$, so
$\xi''\xi''''/(\xi''')^2\to(k-1)/k<1\le\kappa$ as $t\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
By Lemma~\ref{lem:bijection}, $\zeta=\hat\gamma$ minimizes $\Pw$, and $\Sg_\zeta=w^{-1}(\Sg_\gamma)$, where $w^{-1}$ is an
increasing homeomorphism of $[0,1)$ fixing $0$. Part~(i) is Proposition~\ref{prop:initial}. Part~(ii) is
Lemma~\ref{lem:plateau}, transported by Lemma~\ref{lem:bijection}; if $\sup\Sg_\gamma<1$, then $\gamma$ would be constant
on $(\sup\Sg_\gamma,1)$.

(iii) Let $(u_a,u_b)=(w^{-1}(t_a),w^{-1}(t_b))$, which is a component of $[0,1)\setminus\Sg_\zeta$ with
$u_a,u_b\in\Sg_\zeta$ and $\mu((u_a,u_b))=0$; here $u_a\in\Sg_\zeta$ because a component of the form $[0,u_b)$ is excluded
by~(i). Suppose that $\xi''\xi''''-3(\xi''')^2\ge0$ on $(t_a,t_b)$. Then $w'''\le0$ on $(u_a,u_b)$ by
Lemma~\ref{lem:weight}. If $u_a=0$, then~\eqref{eq:C3} holds on $(0,t_b)$ and Lemma~\ref{lem:two-spin} gives
$\xi''(0)>0$. Proposition~\ref{prop:interior} now gives a contradiction.

(iv) Let $\xi''(0)=0$ and suppose that $s_n\downarrow0$ with $s_n\in\Sg_\zeta\cap(0,1)$. By Lemma~\ref{lem:contact},
$\qh(s_n)=w(s_n)$. Since $\qh(0)=0$ and $\qh\in C^1[0,1)$, $\qh(s_n)/s_n\to\qh'(0)<\infty$. But
$w(s)/s=s^{-1}\int_0^sw'\ge w'(s)\to+\infty$ by Lemma~\ref{lem:weight}, a contradiction. So $\Sg_\zeta\cap(0,b)=\emptyset$
for some $b>0$. Since $0\in\Sg_\zeta$ by~(i), $\mu(\{0\})>0$, that is $\zeta(0)>0$. Transporting by
Lemma~\ref{lem:bijection}, $\gamma(0)=S^{-1/2}\zeta(0)>0$ and $\mu_\gamma((0,w(b)))=0$.
\end{proof}

In the original variables, the obstruction in~(iv) reads $q'(0)=\xi''(0)\,\E[\partial_x^2\Psi_\gamma(0,0)^2]=0$ for
$q(t)=\E[\partial_x\Psi_\gamma(t,X_t)^2]$, whereas contact $q(s)=s$ along support points $s\downarrow0$ would force
$q'(0)=1$. It uses only the first-order contact condition, which is also~\cite[Proposition~3]{CHL}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:two-spin} gives $\xi''(0)>0$. Let $\zeta=\hat\gamma$. The relatively open set $[0,1)\setminus\Sg_\zeta$ is a
countable union of components, each of one of the following forms: $[0,b)$, excluded by
Proposition~\ref{prop:initial}; $(a,b)$ with $a,b\in\Sg_\zeta$ and $b<1$, excluded by Proposition~\ref{prop:interior},
since~\eqref{eq:C3} gives $w'''\le0$ on all of $(0,1)$; or $(a,1)$ or all of $[0,1)$, excluded by
Lemma~\ref{lem:plateau}. Hence $\Sg_\zeta=[0,1)$, and $\supp\mu_\gamma=[0,1)$ by Lemma~\ref{lem:bijection}. Strict increase
follows: $\gamma(b)-\gamma(a)=\mu_\gamma((a,b])>0$.

Lemma~\ref{lem:contact} at every $s\in(0,1)$ gives $\qh=w$ there, and $\qh(0)=0=w(0)$, so $\qh=w$ on $[0,1)$.
Differentiating, with $\qh\in C^1[0,1)$ and $w\in C^\infty[0,1]$, gives $\qh'=w'$ on $[0,1)$. By
Lemma~\ref{lem:diffusions} these identities read $\E[\partial_x\Psi_\gamma(t,X_t)^2]=t$ and
$\xi''(t)\,\E[\partial_x^2\Psi_\gamma(t,X_t)^2]=1$.
\end{proof}

The hypothesis $\xi''(0)>0$ enters the argument in two places only: the derivative contact $\qh'(0)\le w'(0)$ when $0$
begins a gap (Lemma~\ref{lem:contact} and Proposition~\ref{prop:interior} with $a=0$), and the smoothness of $w$ at $0$,
used in Section~\ref{sec:regularity}. The reduction, Proposition~\ref{prop:initial} and Lemma~\ref{lem:plateau} do not
need it.

\section{Regularity of the minimizer}\label{sec:regularity}

\begin{proof}[Proof of Corollary~\ref{cor:regularity}]
Assume~\eqref{eq:C3}, so that $\xi''(0)>0$ and $w\in C^\infty[0,1]$ (Lemmas~\ref{lem:two-spin} and~\ref{lem:weight}), and
let $\zeta=\hat\gamma$, which has full support by Theorem~\ref{thm:main}. Write $f_k=\partial_y^k\Phi_\zeta$ and
$a=f_2$, $b=f_3$, $d=f_4$, evaluated along $Y$. The following identities hold for every $\zeta\in\U$; they come from the
equation alone, through the spatially differentiated equation and It\^o's formula~\cite[(6.10)--(6.11)]{OAI281}:
\[
\frac{\dd}{\dd u}\E a^2=\E b^2-2\zeta\,\E a^3\ \text{ for a.e.\ }u,\qquad
\frac{\dd}{\dd u}\E b^2=\E d^2-6\zeta\,\E(ab^2),\qquad
\frac{\dd}{\dd u}\E a^3=3\E(ab^2)-3\zeta\,\E a^4,
\]
the last two wherever $\zeta$ is continuous, which will be everywhere.

\emph{A formula for $\zeta$.} Full support gives $\E a^2=\qh'=w'$, so $\E b^2-2\zeta\E a^3=w''$ a.e. Since $a\ge0$ by
convexity, $\E a^3\ge(\E a^2)^{3/2}=(w')^{3/2}>0$. Hence
\[
\zeta(u)=\frac{\E b^2-w''(u)}{2\,\E a^3}\qquad\text{for every }u\in[0,1),
\]
where the a.e.\ equality extends to every $u$ because the right side is continuous on compact strips and $\zeta$ is
right-continuous, as in~\cite[proof of Corollary~6.4]{OAI281}. The numerator is at least $\E b^2\ge0$, since $w''\le0$.
At $u=0$, $b(0,0)=0$ by evenness and $w''(0)=0$, so $\zeta(0)=0$.

\emph{Smoothness.} The polynomial-moment bootstrap of~\cite[proof of Corollary~6.4]{OAI281} applies verbatim, with the
extra smooth term $w''$ in the ratio: by~\cite[(6.11)]{OAI281}, if $\zeta$ and all polynomial moments of the $f_k$ along
$Y$ are $C^k$, then the moments are $C^{k+1}$, and the formula makes $\zeta$ of class $C^{k+1}$. So
$\zeta\in C^\infty[0,1)$.

\emph{Positivity of the density.} Differentiating $\E b^2-2\zeta\E a^3=w''$ gives
\[
2\zeta'\,\E a^3=\E d^2-12\zeta\,\E(ab^2)+6\zeta^2\,\E a^4-w'''.
\]
Fix $u\in(0,1)$ and put $c=\zeta(u)$, which is positive by full support. The fixed-time coercivity bound
of~\cite[proof of Corollary~6.4]{OAI281} uses only $\zeta\in\U$, its monotonicity and $\zeta(u)=c>0$; it gives
$\E[d^2-12c\,ab^2+6c^2a^4]\ge(c^2/1000)\,\E a^4$ at time $u$. With $w'''\le0$ and $\E a^4\ge(\E a^2)^2=(w')^2$,
\[
2\zeta'(u)\,\E a^3\ge\frac{\zeta(u)^2\,\E a^4}{1000}-w'''(u)\ge\frac{\zeta(u)^2\,w'(u)^2}{1000}>0.
\]

\emph{Transport.} By Lemma~\ref{lem:bijection}, $\gamma(t)=S^{-1/2}\zeta(\xi'(t)/S)$, which is $C^\infty$ on $[0,1)$ with
$\gamma(0)=0$ and $\gamma'(t)=S^{-3/2}\xi''(t)\,\zeta'(\xi'(t)/S)>0$ for $0<t<1$. Since $\gamma\in C^1$ and $\gamma(0)=0$,
$\mu_\gamma=\gamma'(t)\,\dd t$.
\end{proof}

\begin{remark}\label{rem:local-regularity}
Without~\eqref{eq:C3}, the same computation applies on any open interval $J\subset(0,1)$ contained in $\Sg_\zeta$: there
$\zeta=(\E b^2-w'')/(2\E a^3)$ and $2\zeta'\E a^3\ge\zeta^2\E a^4/1000-w'''$. The points where $w'''>0$ are exactly those at
which positivity of the density is not automatic.
\end{remark}

\section{The no-overlap-gap assumption}\label{sec:eams}

\begin{proof}[Proof of Corollary~\ref{cor:eams}]
Assumption~2 of~\cite{EAMS} reads: ``A mixed $p$-spin model with mixture $\xi$ is said to satisfy the no-overlap gap
assumption at zero-temperature if there exists $\gamma^*\in\U$ strictly increasing in $[0,1)$ such that
$\Pc(\gamma^*)=\inf_{\gamma\in\U}\Pc(\gamma)$.'' We match the definitions. The Hamiltonian of~\cite[(1.2)]{EAMS} is a
centered Gaussian process on $\Sigma_N$ with covariance $N\xi(R_{12})$~\cite[(1.3)]{EAMS}, as is $H_N$ above, and the
standing assumption $\xi(1+\varepsilon)<\infty$ of~\cite{EAMS} follows from $\sum_p2^{2p}c_{2p}^2<\infty$. The
equation, terminal datum and functional of~\cite[(1.5)--(1.6)]{EAMS} are those of~\eqref{eq:parisi-pde}
and~\eqref{eq:functional}. The class $\U$ of~\cite[(1.4)]{EAMS} omits right-continuity. There $\Phi_\gamma$ is defined by
continuity from step functions, using $\|\Phi_{\gamma_1}-\Phi_{\gamma_2}\|_\infty\le\|\xi''(\gamma_1-\gamma_2)\|_{L^1}$
\cite[Proposition~6.1(c) and \S6]{EAMS}, and modifying $\gamma$ at countably many points does not change
it~\cite[\S6]{EAMS}. On our class $\U$ this $\Phi_\gamma$ equals $\Psi_\gamma$, since both are continuous extensions of the
same Cole--Hopf solutions for step functions and $\|\xi''\cdot\|_{L^1}\le\xi''(1)\|\cdot\|_{L^1}$. Our $\U$ is contained in
theirs, and the right-continuous version of an element of theirs lies in ours with the same value of the functional,
so the two infima coincide.

A minimizer $\gamma^*$ of $\Pc_\xi$ over our $\U$ exists (Remark~\ref{rem:existence}), and by Theorem~\ref{thm:main} it
is strictly increasing on $[0,1)$. So Assumption~2 holds, and~\cite[Corollary~2.2]{EAMS} gives the
conclusion.\footnote{In arXiv version~1 of~\cite{EAMS}, Corollary~2.2 refers to the complexity bound of Theorem~3 as
``Theorem~3.2''.}
\end{proof}

The complexity in~\cite[Theorem~3]{EAMS} is $C(\eta)(\chi+N)+N\chi_1$, where $\chi$ is the cost of evaluating
$\nabla H_N$ at a point and $\chi_1$ that of one coordinate of the gradient of a related Hamiltonian. We have not
worked out an operation count for general $\xi$ analogous to the $C(\eta)N^2$ bound of~\cite[Corollary~7.3]{OAI281}
for SK.

\begin{remark}[failure without a $2$-spin term]\label{rem:eams-fails}
If $\xi''(0)=0$, then Assumption~2 of~\cite{EAMS} fails. Indeed, if $\gamma^*$ were a strictly increasing minimizer in
their class, its right-continuous version $\gamma^*(t+)$ would lie in our $\U$, minimize $\Pc_\xi$ there by the
identification above, and still be strictly increasing, since
$\gamma^*(a+)\le\gamma^*(\frac{a+b}2)<\gamma^*(b)\le\gamma^*(b+)$ for $a<b$. This contradicts
Theorem~\ref{thm:general}(iv). It confirms, for the even pure $p$-spin models with $p\ge4$, the expectation recorded
in~\cite[p.~8]{EAMS}.
\end{remark}

\section{Positive temperature}\label{sec:positive}

Throughout this section $\beta>0$ is the inverse temperature. We use $\Phi_\mu$, $X=X^\mu$ and $\Gamma_\mu$
from~\eqref{eq:parisi-pde-T}--\eqref{eq:X-T}, $S=\xi'(1)$ and the weight $w$ of Lemma~\ref{lem:weight}, and the metric
$d(\mu,\nu)=\int_0^1|\alpha_\mu-\alpha_\nu|\,\dd t$ on $\PM$, which metrizes weak convergence. The same objects for the
covariance $\frac12Su^2$ at the same inverse temperature $\beta$, that is, for the SK model at inverse temperature
$\beta\sqrt S$, in a time variable $u\in[0,1]$, are written $\hat\Phi_\nu$, $\hat X=\hat X^\nu$ and $\Gh_\nu$ for
$\nu\in\PM$; thus
\begin{equation}\label{eq:sk-pde-T}
\partial_u\hat\Phi_\nu=-\frac{\beta^2S}2\bigl(\partial_x^2\hat\Phi_\nu+\alpha_\nu(u)(\partial_x\hat\Phi_\nu)^2\bigr),\qquad
\hat\Phi_\nu(1,x)=\log\cosh x.
\end{equation}
Since $\frac12Su^2$ is itself a mixed even covariance, statements made for every mixed even covariance apply to these
objects as well.

\subsection{Inputs}

\begin{proposition}[inputs at positive temperature]\label{prop:inputs-T}
Let $\xi$ be a mixed even covariance, $\beta>0$ and $\mu\in\PM$. Write $U_t=\partial_x^2\Phi_\mu(t,X_t)$ and
$V_t=\partial_x^3\Phi_\mu(t,X_t)$.
\begin{enumerate}
\item[(a)] \cite[Propositions~1 and~2]{AC15} For every $j\ge0$, $\partial_x^j\Phi_\mu$ exists and is continuous and
bounded on $[0,1]\times\R$; $\partial_x\Phi_\mu(t,\cdot)$ is odd, $|\partial_x\Phi_\mu|\le1$ and $0<\partial_x^2\Phi_\mu\le1$. If
$\alpha_\mu$ is continuous, then $\partial_t\partial_x^j\Phi_\mu$ is continuous. If $d(\mu_n,\mu)\to0$, then
$\partial_x^j\Phi_{\mu_n}\to\partial_x^j\Phi_\mu$ uniformly on $[0,1]\times\R$; and for every polynomial $P$ the function
$t\mapsto\E P(\partial_x\Phi_\mu,\dots,\partial_x^j\Phi_\mu)(t,X^\mu_t)$ is continuous on $[0,1]$, and the same functions
for $\mu_n$ converge to it uniformly.
\item[(b)] \cite[Proposition~3, (20)--(21)]{AC15} $\Gamma_\mu\in C^1[0,1]$, $\Gamma_\mu(0)=0$ and
$\Gamma_\mu'(t)=\beta^2\xi''(t)\,\E U_t^2$. For $0\le t<1$ the right derivative of $\Gamma_\mu'$ at $t$ is
\[
\beta^2\xi'''(t)\,\E U_t^2+\beta^4\xi''(t)^2\,\E V_t^2-2\beta^4\xi''(t)^2\,\mu([0,t])\,\E U_t^3.
\]
Moreover $\Gamma_\mu(1)=\E\tanh^2(X_1)<1$.
\item[(c)] \cite[Proposition~1]{C17}, \cite[Proposition~1.1]{JT17} For every $q\in\supp\mu_\beta$,
$\Gamma_{\mu_\beta}(q)=q$ and $\Gamma_{\mu_\beta}'(q)\le1$.
\item[(d)] (Proposition~\ref{prop:sk-curvature}, whose identities are~\cite[Lemma~4.2(c)]{Pei2610}) Let $\nu\in\PM$, let $(a,b)\subset(0,1)$ be an open interval with
$\nu((a,b))=0$, and put $m=\nu([0,a])$. If $m>0$, then $\Gh_\nu$ is three times continuously differentiable on
$(a,b)$ and $\Gh_\nu'''>0$ there. If $m=0$, then $\Gh_\nu''>0$ on $(a,b)$. The cases $a=0$ and $b=1$ are included.
\end{enumerate}
\end{proposition}

The statements of~\cite{AC15} use the time-changed Brownian motion $B(\beta^2\xi'(t))$ with an exponential weight; by
Girsanov's theorem this weight is the density of the law of $X$ with respect to that of $B(\beta^2\xi'(\cdot))$, so
they hold along $X$~\cite[Section~4]{Pei2610}. The boundedness of every $\partial_x^j\Phi_\mu$ is~\cite[Proposition~5,
(66)]{AC15} for finitely many atoms, extended by~\cite[Proposition~1(i)]{AC15}. In~(c), $\Gamma_{\mu_\beta}'(q)\le1$ is
the inequality $\beta^2\xi''(q)\,\E U_q^2\le1$ of~\cite[(14)]{C17} and~\cite[(1.1.4)]{JT17}, read through~(b).
Part~(d) is Proposition~\ref{prop:sk-curvature} for the SK model at inverse temperature $\beta\sqrt S$. Its case $m>0$
is quantitative, $\Gh_\nu'''(u)\ge10^{-3}(\beta^2S)^3m^2\,\E\,\partial_x^2\hat\Phi_\nu(u,\hat X_u)^4$, and is the only
place where this section depends on~\cite{OAI281}. The case $m=0$ is elementary; see also~\cite[Proposition~3,
(21)]{AC15} and the proof of~\cite[Theorem~1(i)]{AC15}.

\subsection{The time change}

\begin{lemma}[time change at positive temperature]\label{lem:clock-T}
For $\mu\in\PM$ put $\hat\mu=(w^{-1})_\#\mu$, so that $\alpha_{\hat\mu}=\alpha_\mu\circ w$. Then $\mu\mapsto\hat\mu$ is a
bijection of $\PM$ onto itself, $\supp\hat\mu=w^{-1}(\supp\mu)$, and for all $(u,x)\in[0,1]\times\R$
\[
\Phi_\mu(w(u),x)=\hat\Phi_{\hat\mu}(u,x),\qquad\Gamma_\mu(w(u))=\Gh_{\hat\mu}(u).
\]
\end{lemma}

\begin{proof}
The first two assertions hold because $w$ is an increasing homeomorphism of $[0,1]$ (Lemma~\ref{lem:weight}).

\emph{Finitely many atoms.} Between consecutive atoms of $\mu$, and between the last atom and $1$, the solution
of~\eqref{eq:parisi-pde-T} is given by the Cole--Hopf formula $\Phi_\mu(t,x)=m^{-1}\log\E\exp\bigl(m\,\Phi_\mu(t_2,x+
\beta(\xi'(t_2)-\xi'(t))^{1/2}Z)\bigr)$, where $m$ is the value of $\alpha_\mu$ on the interval and $t_2$ its right
end, and by the heat formula when $m=0$~\cite[(11)--(12)]{AC15}. These formulas depend on $t$ only through
$\beta^2\xi'(t)$, and $\beta^2\xi'(w(u))=\beta^2Su$. The atoms of $\hat\mu$ are the points $w^{-1}(q)$ for the atoms $q$
of $\mu$, with the same masses, so the formulas for $\hat\Phi_{\hat\mu}$ are those for $\Phi_\mu$ with $\beta^2Su$ in
place of $\beta^2\xi'(t)$. Backward induction over the atoms gives $\Phi_\mu(w(u),x)=\hat\Phi_{\hat\mu}(u,x)$.

\emph{General $\mu$.} Take $\mu_n$ with finitely many atoms and $d(\mu_n,\mu)\to0$. Since $\dd u=\xi''(t)\,\dd t/S$,
\[
d(\hat\mu_n,\hat\mu)=\int_0^1|\alpha_{\mu_n}-\alpha_\mu|(t)\,\frac{\xi''(t)}S\,\dd t\le\frac{\xi''(1)}S\,d(\mu_n,\mu)\to0,
\]
and Proposition~\ref{prop:inputs-T}(a) for both covariances passes the identity to the limit.

\emph{$\Gamma$.} Let $\hat X=\hat X^{\hat\mu}$ be driven by a Brownian motion $B$, so that its martingale part is
$\beta S^{1/2}B$, and put $X_t=\hat X_{\xi'(t)/S}$. As in the proof of Lemma~\ref{lem:diffusions}, the martingale part
$M_t=\beta S^{1/2}B_{\xi'(t)/S}$ of $X$ has $\langle M\rangle_t=\beta^2\xi'(t)$, and $W_t=\int_0^t(\beta^2\xi''(s))^{-1/2}\,\dd M_s$
is a Brownian motion with $\int_0^t\beta\xi''(s)^{1/2}\,\dd W_s=M_t$. With $\dd u=\xi''(t)\,\dd t/S$ and the identity
just proved, the drift $\beta^2S\,\alpha_{\hat\mu}(u)\,\partial_x\hat\Phi_{\hat\mu}(u,\hat X_u)\,\dd u$ becomes
$\beta^2\xi''(t)\,\alpha_\mu(t)\,\partial_x\Phi_\mu(t,X_t)\,\dd t$, so $X$ solves~\eqref{eq:X-T}. The drift
of~\eqref{eq:X-T} is bounded and Lipschitz in $x$ by Proposition~\ref{prop:inputs-T}(a), and the noise is additive, so
pathwise uniqueness holds and $X$ has the law of $X^\mu$. Hence
$\Gamma_\mu(w(u))=\E[\partial_x\Phi_\mu(w(u),X_{w(u)})^2]=\E[\partial_x\hat\Phi_{\hat\mu}(u,\hat X_u)^2]=\Gh_{\hat\mu}(u)$.
Equivalently, in the representation~\cite[(13), (18)]{AC15}, the substitution $s=w(v)$ turns the exponential weight
of $\mu$ at time $w(u)$ into that of $\hat\mu$ at time $u$.
\end{proof}

Unlike the time change at zero temperature (Lemma~\ref{lem:identification}), this one needs no spatial rescaling:
the horizon stays $1$, the terminal datum stays $\log\cosh x$, and only the coefficient changes, to
$\beta^2\xi'(1)$. It is the time change of~\cite[\S2]{JT16}.

\subsection{Contact and gaps}

In this subsection $\mu=\mu_\beta$, $\hat\mu$ is as in Lemma~\ref{lem:clock-T}, and $\Gh=\Gh_{\hat\mu}$.

\begin{lemma}[contact in the time $u$]\label{lem:contact-T}
Let $\xi$ be a mixed even covariance.
\begin{enumerate}
\item[(i)] $\Gh\in C^1[0,1]$, $\Gh(0)=0$, $\Gh'\ge0$ and $\Gh(1)<1$.
\item[(ii)] $\Gh(u)=w(u)$ for every $u\in\supp\hat\mu$.
\item[(iii)] $\Gh'(u)\le w'(u)$ for every $u\in\supp\hat\mu\cap(0,1)$, and also for $u=0$ if $0\in\supp\hat\mu$ and
$\xi''(0)>0$.
\item[(iv)] $\supp\hat\mu\subset[0,1)$; equivalently $\max\supp\mu_\beta<1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is Proposition~\ref{prop:inputs-T}(b) for the covariance $\frac12Su^2$ at the same inverse temperature $\beta$,
that is, for the SK model at inverse temperature $\beta\sqrt S$. For $u\in\supp\hat\mu$, $t=w(u)$ lies in
$\supp\mu$ by Lemma~\ref{lem:clock-T}, and Proposition~\ref{prop:inputs-T}(c) gives $\Gamma_\mu(t)=t$ and
$\Gamma_\mu'(t)\le1$. Since $\Gh=\Gamma_\mu\circ w$, we get $\Gh(u)=w(u)$, and, where $w$ is differentiable,
$\Gh'(u)=\Gamma_\mu'(w(u))\,w'(u)\le w'(u)$. By Lemma~\ref{lem:weight}, $w$ is $C^1$ with $w'>0$ on $(0,1]$, and on $[0,1]$
if $\xi''(0)>0$. This proves (ii) and (iii). For (iv), if $1\in\supp\hat\mu$ then $\Gh(1)=w(1)=1$ by (ii),
contradicting (i).
\end{proof}

\begin{proposition}[no initial gap]\label{prop:initial-T}
For every mixed even covariance and every $\beta>0$, $0\in\supp\mu_\beta$.
\end{proposition}

\begin{proof}
Suppose $0\notin\supp\hat\mu$. The support is nonempty and closed, so $b=\min\supp\hat\mu$ satisfies $0<b<1$ by
Lemma~\ref{lem:contact-T}(iv), and $\hat\mu([0,b))=0$. Thus $(0,b)$ is an interval with $\hat\mu((0,b))=0$ and
$\hat\mu([0,0])=0$, and Proposition~\ref{prop:inputs-T}(d) with $m=0$ makes $\Gh'$ strictly increasing on $(0,b)$. By
Lemma~\ref{lem:weight}, $w'$ is nonincreasing. So $D=w'-\Gh'$ is strictly decreasing on $(0,b)$ and continuous on
$(0,b]$, with $D(b)\ge0$ by Lemma~\ref{lem:contact-T}(iii); hence $D>0$ on $(0,b)$. But
$\int_\epsilon^bD=[w-\Gh]_\epsilon^b\to(w(b)-\Gh(b))-(w(0)-\Gh(0))=0$ as $\epsilon\downarrow0$, by
Lemma~\ref{lem:contact-T}(i)--(ii) and $w(0)=0$, while $\int_\epsilon^bD$ is positive and nondecreasing as
$\epsilon\downarrow0$. This contradiction shows $0\in\supp\hat\mu$, and $0=w(0)\in\supp\mu_\beta$.
\end{proof}

\begin{proposition}[no gap where $w'''\le0$]\label{prop:interior-T}
Let $0\le a<b<1$ be such that $w'''\le0$ on $(a,b)$ and, if $a=0$, $\xi''(0)>0$. Then it is impossible that
$a,b\in\supp\hat\mu$ and $\hat\mu((a,b))=0$.
\end{proposition}

\begin{proof}
Suppose $a,b\in\supp\hat\mu$ and $\hat\mu((a,b))=0$. The height $m=\hat\mu([0,a])$ is positive: if $a>0$, then
$m\ge\hat\mu((a-\delta,a])>0$ for small $\delta>0$, since $a\in\supp\hat\mu$; if $a=0$, then
$m=\hat\mu(\{0\})=\hat\mu([0,\delta))>0$ for $0<\delta<b$. Proposition~\ref{prop:inputs-T}(d) with $m>0$ gives
$\Gh\in C^3(a,b)$ and $\Gh'''>0$ on $(a,b)$. Put $D=w'-\Gh'$. It is continuous on $[a,b]$, at $a=0$ because
$\xi''(0)>0$; $D(a)\ge0$ and $D(b)\ge0$ by Lemma~\ref{lem:contact-T}(iii); and $D''=w'''-\Gh'''<0$ on $(a,b)$. The chord
argument in the proof of Proposition~\ref{prop:interior} gives $D>0$ on $(a,b)$, so $\int_a^bD>0$. But
$\int_a^bD=[w-\Gh]_a^b=0$ by Lemma~\ref{lem:contact-T}(ii), a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:positive-general}]
Part~(i) is Proposition~\ref{prop:initial-T}. For~(ii), let $0\le a<b$ be points of $\supp\mu_\beta$ with
$\mu_\beta((a,b))=0$, and suppose that $\xi''\xi''''\ge3(\xi''')^2$ on $(a,b)$. Put $u_a=w^{-1}(a)$ and
$u_b=w^{-1}(b)$. By Lemma~\ref{lem:clock-T}, $u_a,u_b\in\supp\hat\mu$ and $\hat\mu((u_a,u_b))=\mu_\beta((a,b))=0$; by
Lemma~\ref{lem:contact-T}(iv), $u_b<1$; and by Lemma~\ref{lem:weight}, $w'''\le0$ on $(u_a,u_b)$. If $a=0$, then
Lemma~\ref{lem:two-spin}, applied on $(0,b)$, gives $\xi''(0)>0$. Proposition~\ref{prop:interior-T} now gives a
contradiction.
\end{proof}

\subsection{The identity at the origin}

\begin{proposition}[the identity at the origin]\label{prop:marginality}
Let $\xi$ be a mixed even covariance and $\beta>0$. Then~\eqref{eq:marginality} holds for every $\mu\in\PM$.
\end{proposition}

\begin{proof}
\emph{Continuous $\alpha_\mu$.} Write $r=\partial_x\Phi_\mu$ and $v=\partial_x^2\Phi_\mu$, and let
$\mathcal L=\partial_t+\beta^2\xi''\alpha_\mu r\,\partial_x+\frac12\beta^2\xi''\partial_x^2$ be the space-time generator
of $X$. By Proposition~\ref{prop:inputs-T}(a), $r$ and $v$ are $C^1$ in $t$ and smooth in $x$, and differentiating
\eqref{eq:parisi-pde-T} in $x$ gives
\[
\mathcal Lr=0,\qquad\mathcal Lv=-\beta^2\xi''\alpha_\mu v^2,\qquad\mathcal L(r^2)=2r\,\mathcal Lr+\beta^2\xi''v^2=\beta^2\xi''v^2.
\]
So $\mathcal L(v+r^2)=\beta^2\xi''(1-\alpha_\mu)v^2$. By It\^o's formula, the process
$(v+r^2)(t,X_t)-\int_0^t\beta^2\xi''(s)(1-\alpha_\mu(s))v(s,X_s)^2\,\dd s$ is a martingale, since its integrand
$(\partial_xv+2rv)\,\beta\xi''^{1/2}$ is bounded. Taking expectations between $0$ and $1$ and using
Proposition~\ref{prop:inputs-T}(b),
\[
\E\bigl[(v+r^2)(1,X_1)\bigr]-(v+r^2)(0,0)=\int_0^1\bigl(1-\alpha_\mu(t)\bigr)\,\Gamma_\mu'(t)\,\dd t.
\]
At $t=1$, $v+r^2=\cosh^{-2}x+\tanh^2x=1$. At $t=0$, $X_0=0$ and $r(0,0)=0$ because $r(0,\cdot)$ is odd. This
is~\eqref{eq:marginality}. It is the case $L(y_1,y_2)=y_2+y_1^2$ of~\cite[Lemma~2, (38)]{AC15}.

\emph{General $\mu$.} Let $Q$ have law $\mu$, let $\vartheta$ be independent of $Q$ with a density that is continuous
on $\R$ and supported in $[0,1]$, and let $\mu_n$ be the law of $(Q+\vartheta/n)/(1+1/n)$. Then $\mu_n\in\PM$ has a continuous
density, and $\mu_n\to\mu$ weakly, so $\alpha_{\mu_n}\to\alpha_\mu$ at every continuity point of $\alpha_\mu$, hence almost
everywhere and in $d$. By Proposition~\ref{prop:inputs-T}(a)--(b), $\partial_x^2\Phi_{\mu_n}(0,0)\to\partial_x^2\Phi_\mu(0,0)$
and $\Gamma_{\mu_n}'\to\Gamma_\mu'$ uniformly on $[0,1]$, while $1-\alpha_{\mu_n}\to1-\alpha_\mu$ almost everywhere and
boundedly. Dominated convergence gives~\eqref{eq:marginality} for $\mu$.
\end{proof}

For $\mu=\delta_0$ both sides of~\eqref{eq:marginality} equal $1$. For $\mu=\delta_1$ the identity reads
$\E\cosh^{-2}(\beta\xi'(1)^{1/2}Z)=1-\E\tanh^2(\beta\xi'(1)^{1/2}Z)$ with $Z$ standard Gaussian.

\begin{corollary}[an interval of support at the origin]\label{cor:bottom}
Let $\xi$ be a mixed even covariance with $\xi''(0)>0$, let $\beta>0$, and suppose that $[0,\tau]\subset\supp\mu_\beta$
for some $\tau>0$. Write $\mu=\mu_\beta$ and $U_0=\partial_x^2\Phi_\mu(0,0)$.
\begin{enumerate}
\item[(a)] $\Gamma_\mu(t)=t$ and $\Gamma_\mu'(t)=1$ for $0\le t\le\tau$.
\item[(b)] $\beta^2\xi''(0)\,U_0^2=1$ and $0<U_0<1$; hence $\beta^2\xi''(0)>1$.
\item[(c)] $\mu(\{0\})=0$.
\item[(d)] $\alpha_\mu\in C^\infty([0,\tau))$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By Proposition~\ref{prop:inputs-T}(c), $\Gamma_\mu(t)=t$ on $[0,\tau]$, and $\Gamma_\mu\in C^1[0,1]$, so $\Gamma_\mu'=1$
on $[0,\tau]$, with one-sided derivatives at the ends.

(b) Since $X_0=0$, Proposition~\ref{prop:inputs-T}(b) gives $\Gamma_\mu'(0)=\beta^2\xi''(0)\,U_0^2$, which equals $1$ by~(a).
In~\eqref{eq:marginality}, $\Gamma_\mu'\ge0$ everywhere and $\Gamma_\mu'=1$ on $[0,\tau]$; and $1-\alpha_\mu(t)\ge\mu((t,\tau])>0$
for $t<\tau$, because the open interval $(t,\tau)$ lies in $[0,\tau]\subset\supp\mu$. Hence
$U_0\le1-\int_0^\tau(1-\alpha_\mu)<1$, and $U_0>0$ by
Proposition~\ref{prop:inputs-T}(a). So $\beta^2\xi''(0)=U_0^{-2}>1$.

(c) By~(a), the right derivative of $\Gamma_\mu'$ at $0$ vanishes. By Proposition~\ref{prop:inputs-T}(b) it equals
$\beta^2\xi'''(0)\,U_0^2+\beta^4\xi''(0)^2\,\partial_x^3\Phi_\mu(0,0)^2-2\beta^4\xi''(0)^2\,\mu(\{0\})\,U_0^3$. Here
$\xi'''(0)=0$ by~\eqref{eq:xi-facts}, $\partial_x^3\Phi_\mu(0,\cdot)$ is odd, so it vanishes at $0$, and
$\xi''(0)U_0>0$. Hence $\mu(\{0\})=0$.

(d) This is~\cite[Theorem~2(ii)]{AC15} with $(a,b)=(0,\tau)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:marginality-intro}]
The identity is Proposition~\ref{prop:marginality}, and the consequences are Corollary~\ref{cor:bottom}(b)--(c).
\end{proof}

\subsection{The replica-symmetric phase}

\begin{proposition}[the replica-symmetric phase]\label{prop:rs}
Let $\xi$ be a mixed even covariance and $\beta>0$.
\begin{enumerate}
\item[(a)] If $\mu_\beta=\delta_0$, then $\beta^2\xi''(0)\le1$.
\item[(b)] If $\xi$ satisfies~\eqref{eq:C3} and $\beta^2\xi''(0)\le1$, then $\mu_\beta=\delta_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $\mu=\delta_0$, $\alpha_\mu\equiv1$ and $\Phi_{\delta_0}(t,x)=\log\cosh x+\frac{\beta^2}2(\xi'(1)-\xi'(t))$, so
$\partial_x^2\Phi_{\delta_0}(0,0)=1$, and Proposition~\ref{prop:inputs-T}(b)--(c) at $q=0$ give
$\beta^2\xi''(0)=\Gamma_{\delta_0}'(0)\le1$. This is~\cite[Remark~1, (15)]{C17} at $q=0$ and zero field.

(b) By Lemma~\ref{lem:two-spin}, $\xi''(0)>0$, so $w\in C^\infty[0,1]$. The image of $\delta_0$ under $w^{-1}$ is
$\delta_0$, and $(0,1)$ is an interval of height $\delta_0([0,0])=1$ for it. Write $\Gh=\Gh_{\delta_0}$.
Proposition~\ref{prop:inputs-T}(d) with $m=1$ gives $\Gh\in C^3(0,1)$ and $\Gh'''>0$ on $(0,1)$. By~\eqref{eq:C3} and
Lemma~\ref{lem:weight}, $w'''\le0$ on $(0,1)$. So $D=w'-\Gh'$ is continuous on $[0,1]$ and strictly concave. At $u=0$,
$\Gh'(0)=\beta^2S\,\partial_x^2\hat\Phi_{\delta_0}(0,0)^2=\beta^2S$ by Proposition~\ref{prop:inputs-T}(b), and
$w'(0)=S/\xi''(0)$, so
\[
D(0)=\frac{S\bigl(1-\beta^2\xi''(0)\bigr)}{\xi''(0)}\ge0.
\]
By concavity, $\{D\ge0\}=[0,u_*]$ for some $u_*\in[0,1]$. Put $k=\Gh-w$. Then $k(0)=0$ and $k'=-D$, so $k$ is
nonincreasing on $[0,u_*]$ and increasing on $[u_*,1]$, and $k(1)=\Gh(1)-1<0$ by
Proposition~\ref{prop:inputs-T}(b). Hence $k\le\max\{k(0),k(1)\}=0$ on $[0,1]$, and by Lemma~\ref{lem:clock-T},
$\Gamma_{\delta_0}(t)\le t$ for $0\le t\le1$.

Now let $q\in[0,1]$ and $\mu_\theta=(1-\theta)\delta_0+\theta\delta_q$. Since $\alpha_{\delta_q}-\alpha_{\delta_0}=-\1_{[0,q)}$,
\cite[Theorem~2, (12)]{C17} gives
\[
\frac{\dd}{\dd\theta}\Big|_{\theta=0+}\Pc_\beta(\mu_\theta)=-\frac{\beta^2}2\int_0^q\xi''(r)\bigl(\Gamma_{\delta_0}(r)-r\bigr)\,\dd r\ge0.
\]
By the implication (iii)~$\Rightarrow$~(i) of~\cite[Theorem~2]{C17}, which rests on the strict convexity of the Parisi
functional~\cite[Theorem~2]{ACu}, $\delta_0$ is the Parisi measure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
By Lemma~\ref{lem:two-spin}, $\xi''(0)>0$.

(i) By Proposition~\ref{prop:initial-T}, $0\in\supp\mu_\beta$, and $q_\beta<1$ by Lemma~\ref{lem:contact-T}(iv). The relatively
open set $[0,q_\beta]\setminus\supp\mu_\beta$ is a countable union of disjoint open intervals $(a,b)$. Each endpoint
lies in $\supp\mu_\beta$: otherwise it would have a neighborhood disjoint from the closed support, contradicting the
maximality of the component, and the extreme cases are covered by $0,q_\beta\in\supp\mu_\beta$. Each such interval has
$\mu_\beta((a,b))=0$, and~\eqref{eq:C3} holds on it, so Theorem~\ref{thm:positive-general}(ii) excludes it. Hence
$\supp\mu_\beta=[0,q_\beta]$.

(ii) This is Proposition~\ref{prop:rs}.

(iii) If $\beta^2\xi''(0)>1$, then $\mu_\beta\ne\delta_0$ by~(ii); since $0\in\supp\mu_\beta$, this gives $q_\beta>0$, and
$q_\beta<1$ by~(i). Corollary~\ref{cor:bottom} with $\tau=q_\beta$ gives $\mu_\beta(\{0\})=0$,
$\alpha_{\mu_\beta}\in C^\infty([0,q_\beta))$, and $\Gamma_{\mu_\beta}(t)=t$, $\Gamma_{\mu_\beta}'(t)=1$ on $[0,q_\beta]$, which by
Proposition~\ref{prop:inputs-T}(b) are the two displayed identities.
\end{proof}

\begin{remark}\label{rem:rs-second}
Part~(i) of Theorem~\ref{thm:positive} is proved without Proposition~\ref{prop:rs}, and it gives a second proof of
Proposition~\ref{prop:rs}(b): under~\eqref{eq:C3}, if $q_\beta>0$, then Corollary~\ref{cor:bottom}(b) with
$\tau=q_\beta$ gives $\beta^2\xi''(0)>1$. This route uses neither~\cite[Theorem~2]{C17} nor the uniqueness of the
minimizer.
\end{remark}

\section{Discussion and open problems}\label{sec:discussion}

\emph{What the argument uses.} On a gap $(a,b)$ of $\Sg_\zeta$, the proof of Proposition~\ref{prop:interior} uses only
the values $\qh=w$ at $a$ and $b$, the derivative contact $\qh'\le w'$ at $a$ and $b$, and the sign $\qh'''>0$ on
$(a,b)$. If $w'''>0$ on an open interval containing $[a,b]$, these facts are consistent, for instance with $\qh=w$ on
$[a,b]$. So~\eqref{eq:C3} is exactly the reach of an argument that uses only this information, and
Theorem~\ref{thm:general}(iii) is its localized form. The same witness also satisfies the two constraints that the proof
discards, $\int_a^b(\qh-w)=0$ and $G\ge0$ on $(a,b)$, so these alone do not extend the reach. The input
from~\cite{OAI281} is, however, quantitative: on a gap where $\zeta=c$, Proposition~\ref{prop:inputs}(c) and
$\E(\partial_y^2\Phi_\zeta)^4\ge(\qh')^2$ give $\qh'''\ge c^2(\qh')^2/1000$. Whether this bound, used together with the
discarded constraints, extends the reach of the argument is open. The same applies at positive temperature:
Proposition~\ref{prop:interior-T} uses the same three facts with $\Gh$ in place of $\qh$, and
Proposition~\ref{prop:rs}(b) uses~\eqref{eq:C3} only through the concavity of $w'$ on $(0,1)$.

\emph{The spherical condition.} Is (C$_{3/2}$), concavity of $(\xi'')^{-1/2}$, sufficient for full support in the Ising
model? For spherical spins it is the no-overlap-gap condition~\cite[Remark~2.3]{EAMS}, and for $at^2+bt^4$ it reads
$a\ge12b$ (Section~\ref{sec:example}). We know no counterexample to full support under (C$_{3/2}$), and its status is
open. By Lemma~\ref{lem:weight}, (C$_{3/2}$) says that $(w')^{-1/2}$ is convex. If $(\qh')^{-1/2}$ were strictly
concave on every positive constant interval, then on a gap $(a,b)$ the function $(\qh')^{-1/2}-(w')^{-1/2}$ would be
strictly concave, and nonnegative at $a$ and $b$ by the derivative contact $\qh'\le w'$; it would then be positive
inside, so $\qh'<w'$ on $(a,b)$, contradicting $\int_a^b(w'-\qh')=0$ as in Proposition~\ref{prop:interior}. Numerically,
this hypothesis fails for large plateau values: for the single plateau $\zeta\equiv c$ on $[0,1)$, a numerical evaluation of $\qh$ by
quadrature shows that $(\qh')^{-1/2}$ is not concave on $[0.1,0.8]$ for $c=2,4,8$, although it is for $c=1/2,1$.
Heuristically, $\qh'(u)$ behaves like $Cu^{-1/2}e^{-c^2u/2}$ for large $c$, and a monotone transform $F$ with $F(\qh')$
convex for all such profiles must be of the form $G\circ\log$ with $G$ convex and increasing. This suggests that
comparisons of this type can reach at best (C$_2$), that is concavity of $\log w'$, or $a\ge18b$ for $at^2+bt^4$. In
the same way, if $\qh'$ were strictly log-convex on every positive constant interval, the argument applied to
$\log w'-\log\qh'$ would exclude gaps on $t$-intervals where (C$_2$) holds. By~\cite[(2.13)--(2.14)]{OAI281},
log-convexity of $\qh'$ on an interval where $\zeta=c>0$ reads
\[
\E f_2^2\cdot\E\bigl[f_4^2-12c\,f_2f_3^2+6c^2f_2^4\bigr]\ge\bigl(\E\bigl[f_3^2-2c\,f_2^3\bigr]\bigr)^2,\qquad f_k=\partial_y^k\Phi_\zeta(u,Y_u).
\]
We can neither prove nor refute this inequality.

\emph{External field.} We have assumed zero external field, which enters through the evenness of $\Phi_\zeta$ and
the initial condition $Y_0=0$, as in~\cite{OAI281}. At positive temperature it enters in the same way, through
$\Gh(0)=0=w(0)$, and through the curvature input of Proposition~\ref{prop:sk-curvature}, which is proved at zero field.
We make no claim in a nonzero field.

\emph{Positive temperature.} Hypothesis~(H) of~\cite[\S1.2]{Pei2610}, that $0$ is an accumulation point of
$\supp\mu_\beta$, was known for SK at every $\beta>1$~\cite[Theorem~1.1]{Lopatto} and for covariances $\beta^2\xi$
that are $C^4$-close to $t^2/2$ with $\beta^2\xi''(0)>1$~\cite[Proposition~8.4(b)]{Pei2610}, and it fails when
$\beta^2\xi''(0)<1$~\cite[Theorem~1(ii)]{AC15}; see also~\cite[Theorem~4(b)]{Pei2610}. Theorem~\ref{thm:positive}(iii)
gives it for every mixture satisfying~\eqref{eq:C3} with $\beta^2\xi''(0)>1$. Three questions about these measures
remain open. First, positivity of the density $\rho$ on $(0,q_\beta)$. At zero temperature,
Corollary~\ref{cor:regularity} obtains $\gamma'>0$ from a fixed-time coercivity bound in the proof
of~\cite[Corollary~6.4]{OAI281}. At positive temperature the curvature input, Proposition~\ref{prop:sk-curvature},
covers only intervals on which the order parameter is constant, and we have not proved the fixed-time bound that
would be needed on the support. Second, continuity of the transition: as $\beta$ decreases to $\xi''(0)^{-1/2}$,
Proposition~\ref{prop:marginality-intro} gives $\int_0^1(1-\alpha_{\mu_\beta})\Gamma_{\mu_\beta}'=1-(\beta^2\xi''(0))^{-1/2}\to0$,
which alone does not force $q_\beta\to0$. Third, the atom at $q_\beta$: we do not decide in general whether
$\mu_\beta(\{q_\beta\})>0$. For SK it holds at every $\beta>1$~\cite[Theorem~1.1]{Lopatto}. Earlier, Auffinger and Chen
proved it when $1<\beta^2\xi''(0)\le9/4$ and $\beta^2\xi'''(1)/6+\frac23(\beta^2\xi''(1))^{1/2}\le1$~\cite[Theorem~4
and (6)]{AC15}. This includes SK for $1<\beta\le3/2$~\cite[Example~3]{AC15}, and $\xi(t)=t^2/2+\varepsilon t^4$ with
$0\le\varepsilon\le1/60$ for $1<\beta\le6/5$.

\appendix

\section{Curvature on plateaus at positive temperature}\label{app:curvature}

In this appendix $\xi(t)=t^2/2$, the SK covariance, and $\beta>0$. For $\nu\in\PM$, equations~\eqref{eq:parisi-pde-T}
and~\eqref{eq:X-T} read
\begin{gather*}
\partial_t\Phi_\nu=-\frac{\beta^2}2\bigl(\partial_x^2\Phi_\nu+\alpha_\nu(t)(\partial_x\Phi_\nu)^2\bigr),\qquad
\Phi_\nu(1,x)=\log\cosh x,\\
\dd X_t=\beta^2\alpha_\nu(t)\,\partial_x\Phi_\nu(t,X_t)\,\dd t+\beta\,\dd W_t,\qquad X_0=0,
\end{gather*}
with $X=X^\nu$ and $\Gamma_\nu(t)=\E[\partial_x\Phi_\nu(t,X_t)^2]$. Since $t^2/2$ is a mixed even covariance,
Proposition~\ref{prop:inputs-T}(a)--(b) applies. Along $X$ we write
\[
U_t=\partial_x^2\Phi_\nu(t,X_t),\qquad V_t=\partial_x^3\Phi_\nu(t,X_t),\qquad R_t=\partial_x^4\Phi_\nu(t,X_t).
\]

\begin{proposition}[curvature on plateaus]\label{prop:sk-curvature}
Let $\xi(t)=t^2/2$, $\beta>0$ and $\nu\in\PM$. Let $0\le a<b\le1$ with $\nu((a,b))=0$, and put $m=\nu([0,a])$. Then
$\Gamma_\nu$ is three times continuously differentiable on $(a,b)$, and there
\begin{equation}\label{eq:plateau-derivatives}
\Gamma_\nu''(t)=\beta^4\,\E\bigl[V_t^2-2mU_t^3\bigr],\qquad
\Gamma_\nu'''(t)=\beta^6\,\E\bigl[R_t^2-12mU_tV_t^2+6m^2U_t^4\bigr].
\end{equation}
\begin{enumerate}
\item[(a)] If $m>0$, then for every $t\in(a,b)$
\[
\E\bigl[R_t^2-12mU_tV_t^2+6m^2U_t^4\bigr]\ge\frac{m^2}{1000}\,\E U_t^4,\qquad\text{hence}\qquad
\Gamma_\nu'''(t)\ge\frac{\beta^6m^2}{1000}\,\E U_t^4>0.
\]
In particular $\Gamma_\nu'$ is strictly convex on $(a,b)$.
\item[(b)] If $m=0$, then $\Gamma_\nu''(t)=\beta^4\,\E V_t^2>0$ for every $t\in(a,b)$, so $\Gamma_\nu'$ is strictly increasing
on $(a,b)$.
\end{enumerate}
\end{proposition}

The cases $a=0$, where $m=\nu(\{0\})$, and $m=1$ are included. Part~(a) is a positive-temperature counterpart
of~\cite[Proposition~5.1]{OAI281} (Proposition~\ref{prop:inputs}(c)), and its proof rests on the same finite-step
coercivity inequality~\cite[Section~3 and Proposition~4.2]{OAI281}. We use that inequality only in the special case
below, with equal steps, at the grid times and with the constant $1/1000$. This special case is also proved in the
Lean formalization released with~\cite{OAI281}, as the theorem \texttt{finite\_feedback\_coercivity} in the file
\texttt{SKSupport/Density/FiniteDensity.lean}: Proposition~\ref{prop:finite-step} is its case with \texttt{M}${}=K$,
step width \texttt{h}${}=1/D$ and \texttt{N}${}=D$, the sequence $c$ being extended constantly past $D-1$, that is,
$c_j=c_{D-1}$ for $j\ge D$. As recalled in Section~\ref{sec:intro}, \cite{OAI281} is an AI-produced preprint released
by OpenAI and has not been refereed. The identities~\eqref{eq:plateau-derivatives} and part~(b) do not depend
on~\cite{OAI281}. The identities are~\cite[Lemma~4.2(c)]{Pei2610} for the covariance $\beta^2t^2/2$, the first one is
also~\cite[Proposition~3, (21)]{AC15}, and in the normalization of~\cite{OAI281} they
are~\cite[(2.13)--(2.14)]{OAI281}, which are derived there from the same It\^o drifts. The argument for part~(b) is
that of~\cite[Lemma~2.3]{OAI281} for $c=0$, carried out at positive temperature, and the approximants in the proof of
part~(a) follow~\cite[proof of Lemma~2.3]{OAI281}. The proposition holds for every $\nu\in\PM$; minimality plays no
role.

\begin{proposition}[finite-step coercivity~\cite{OAI281}]\label{prop:finite-step}
Let $D\ge2$ be an integer, $K>0$ and $0<c_0\le c_1\le\dots\le c_{D-1}\le K$, and put $\gamma=c_j$ on
$[j/D,(j+1)/D)$ for $0\le j<D$. Let $\varphi$ be the solution of
\[
\partial_t\varphi=-\tfrac12\bigl(\partial_x^2\varphi+\gamma(t)(\partial_x\varphi)^2\bigr)\ \text{ on }[0,1]\times\R,\qquad
\varphi(1,x)=K^{-1}\log(2\cosh Kx),
\]
given on each step by the Cole--Hopf formula~\eqref{eq:cole-hopf}, and let $\tilde X$ solve
$\dd\tilde X_t=\gamma(t)\,\partial_x\varphi(t,\tilde X_t)\,\dd t+\dd W_t$, $\tilde X_0=0$. Let $0<i<D$ be an integer and
$r=c_i\,\partial_x\varphi(i/D,\cdot)$. Then
\[
\E\bigl[(r''')^2-12\,r'(r'')^2+6(r')^4\bigr](\tilde X_{i/D})\ge\frac1{1000}\,\E\,r'(\tilde X_{i/D})^4,
\]
where primes denote derivatives in $x$.
\end{proposition}

In~\cite{OAI281} this is the integrated coercivity inequality~\cite[Proposition~4.2]{OAI281}, whose hypotheses are
verified for the finite-step data of~\cite[Section~3]{OAI281} by~\cite[Lemmas~3.2--3.4]{OAI281}; there adjacent steps
may carry equal values. In the application below, $\gamma$ is constant on a neighborhood of $i/D$, so $i/D$ lies
inside a step of a partition by points of the grid $\{j/D\}$.

\begin{proof}[Proof of Proposition~\ref{prop:sk-curvature}]
\emph{The identities~\eqref{eq:plateau-derivatives}.} On $(a,b)$ we have $\alpha_\nu=m$, so on every
$[a',b']\subset(a,b)$, $\Phi_\nu$ is given by the Cole--Hopf formula
$\Phi_\nu(t,x)=m^{-1}\log\E\exp\bigl(m\,\Phi_\nu(b',x+\beta(b'-t)^{1/2}Z)\bigr)$, and by the heat formula if $m=0$:
this holds for measures with finitely many atoms and $\alpha=m$ on $[a',b']$, and passes to $\nu$, a limit of such
measures, by the uniform convergence in Proposition~\ref{prop:inputs-T}(a) (see also~\cite[Section~4]{Pei2610}). So
$\Phi_\nu$ is smooth on $(a,b)\times\R$, and by the equation and Proposition~\ref{prop:inputs-T}(a) all its derivatives
are bounded on $[a',b']\times\R$. Differentiating the equation in $x$ and applying It\^o's formula along $X$, as
in~\cite[proof of Lemma~2.3]{OAI281}, gives on $(a,b)$
\[
\dd U_t=-\beta^2mU_t^2\,\dd t+\beta V_t\,\dd W_t,\qquad\dd V_t=-3\beta^2mU_tV_t\,\dd t+\beta R_t\,\dd W_t.
\]
Hence $\dd(U_t^2)=\beta^2(V_t^2-2mU_t^3)\,\dd t+\dd M_t$ and
$\dd(V_t^2-2mU_t^3)=\beta^2(R_t^2-12mU_tV_t^2+6m^2U_t^4)\,\dd t+\dd M'_t$, with martingales $M,M'$ whose
integrands are bounded on $[a',b']$. Taking expectations, using $\Gamma_\nu'=\beta^2\E U_t^2$
(Proposition~\ref{prop:inputs-T}(b)) and the continuity in $t$ of the expectations of polynomials in $U,V,R$
(Proposition~\ref{prop:inputs-T}(a)), we obtain $\Gamma_\nu\in C^3(a,b)$ and~\eqref{eq:plateau-derivatives}.

\emph{Part~(b).} If $m=0$, then~\eqref{eq:plateau-derivatives} gives $\Gamma_\nu''=\beta^4\E V_t^2$. Suppose that
$\E V_t^2=0$ for some $t\in(a,b)$; then $t>0$. The drift of $X$ is bounded, so by Girsanov's theorem the law of $X_t$
is equivalent to the Gaussian law $N(0,\beta^2t)$ and charges every open set. Since $\partial_x^3\Phi_\nu(t,\cdot)$ is
continuous, it vanishes identically. Then $\partial_x\Phi_\nu(t,\cdot)$ is affine and, being bounded by $1$, constant,
so $\partial_x^2\Phi_\nu(t,\cdot)\equiv0$, contradicting $\partial_x^2\Phi_\nu>0$ (Proposition~\ref{prop:inputs-T}(a)).
Hence $\Gamma_\nu''>0$ on $(a,b)$.

\emph{Part~(a), approximants.} Let $m>0$. As in~\cite[proof of Lemma~2.3]{OAI281}, the approximants keep the value
$m$ near $t$, are discretized separately on each side, and carry a positive lower cutoff below $m$. In addition, all
their breakpoints lie on a uniform rational grid, and the terminal datum is not smoothed. Fix a rational $t\in(a,b)$
and a rational $\delta>0$ with
$J=[t-\delta,t+\delta]\subset(a,b)$. Then $\alpha_\nu=m$ on $J$, $\alpha_\nu\le m$ on $[0,t-\delta]$ and $\alpha_\nu\ge m$
on $[t+\delta,1]$. For integers $n>1/m$ put $\ell_k=k(t-\delta)/n$ and $\rho_k=t+\delta+k(1-t-\delta)/n$ for
$0\le k\le n$, and define $\alpha_n(1)=1$ and, for $0\le k<n$,
\[
\alpha_n=\max\{\alpha_\nu(\ell_k),1/n\}\ \text{on }[\ell_k,\ell_{k+1}),\qquad
\alpha_n=m\ \text{on }[t-\delta,t+\delta),\qquad
\alpha_n=\alpha_\nu(\rho_k)\ \text{on }[\rho_k,\rho_{k+1}).
\]
Since $1/n<m$, $\alpha_n$ is nondecreasing and right-continuous with values in $[1/n,1]$ and finitely many jumps, so it
is the distribution function of a measure $\nu_n\in\PM$ with finitely many atoms. If $s\notin J$ is a continuity point of
$\alpha_\nu$ and not a breakpoint, the breakpoint immediately to the left of $s$ tends to $s$, so
$\alpha_n(s)\to\alpha_\nu(s)$. Hence $\alpha_n\to\alpha_\nu$ almost everywhere, and $d(\nu_n,\nu)\to0$ by dominated
convergence. The breakpoints $\ell_k,\rho_k$ and $t$ are rational; let $D=D_n$ be a common denominator. Then $\alpha_n$
is constant on every cell $[j/D,(j+1)/D)$, and $t=i/D$ with $0<i<D$. Since $t+\delta$ is a multiple of $1/D$ larger
than $t$, the cell $[i/D,(i+1)/D)$ lies in $J$, where $\alpha_n=m$.

\emph{Part~(a), the finite-step inequality.} Put $K=\beta$ and $c_j=\beta\alpha_n(j/D)$ for $0\le j<D$, so that
$0<\beta/n\le c_0\le\dots\le c_{D-1}\le K$, $\gamma=\beta\alpha_n$ on $[0,1)$ and $c_i=\beta m$. Let
$\varphi(s,x)=\beta^{-1}\bigl(\Phi_{\nu_n}(s,\beta x)+\log2\bigr)$. On a step where $\alpha_n=\lambda$, the Cole--Hopf
formula $\Phi_{\nu_n}(s,x)=\lambda^{-1}\log\E\exp\bigl(\lambda\,\Phi_{\nu_n}(s_2,x+\beta(s_2-s)^{1/2}Z)\bigr)$
becomes~\eqref{eq:cole-hopf} for $\varphi$ with $c=\beta\lambda$, and $\varphi(1,x)=\beta^{-1}\log(2\cosh\beta x)$; so $\varphi$ is the function of
Proposition~\ref{prop:finite-step}. With the same Brownian motion, $\tilde X=X^{\nu_n}/\beta$ solves
$\dd\tilde X_s=\beta\alpha_n(s)\,\partial_x\Phi_{\nu_n}(s,X^{\nu_n}_s)\,\dd s+\dd W_s=\gamma(s)\,\partial_x\varphi(s,\tilde X_s)\,\dd s+\dd W_s$,
and the drift is bounded and Lipschitz, so $\tilde X$ is the diffusion of Proposition~\ref{prop:finite-step}. Write
$U^n,V^n,R^n$ for the derivatives of $\Phi_{\nu_n}$ along $X^{\nu_n}$. Since $r=\beta m\,\partial_x\Phi_{\nu_n}(t,\beta\,\cdot)$,
at $x=\tilde X_t$ we have $r'=\beta^2mU^n_t$, $r''=\beta^3mV^n_t$ and $r'''=\beta^4mR^n_t$, so
\[
(r''')^2-12\,r'(r'')^2+6(r')^4=\beta^8m^2\bigl((R^n_t)^2-12mU^n_t(V^n_t)^2+6m^2(U^n_t)^4\bigr),\qquad(r')^4=\beta^8m^4(U^n_t)^4.
\]
Proposition~\ref{prop:finite-step}, divided by $\beta^8m^2$, gives
\begin{equation}\label{eq:finite-step-n}
\E\bigl[(R^n_t)^2-12mU^n_t(V^n_t)^2+6m^2(U^n_t)^4\bigr]\ge\frac{m^2}{1000}\,\E(U^n_t)^4.
\end{equation}

\emph{Part~(a), the limit.} Both sides of~\eqref{eq:finite-step-n} are expectations along $X^{\nu_n}$ of fixed
polynomials in $\partial_x^2\Phi_{\nu_n}$, $\partial_x^3\Phi_{\nu_n}$, $\partial_x^4\Phi_{\nu_n}$ at the fixed time $t$.
Since $d(\nu_n,\nu)\to0$, Proposition~\ref{prop:inputs-T}(a) shows that they converge to the same expressions for $\nu$.
So $F(t)\ge m^2G(t)/1000$ for every rational $t\in(a,b)$, where $F(t)=\E[R_t^2-12mU_tV_t^2+6m^2U_t^4]$ and
$G(t)=\E U_t^4$. Both $F$ and $G$ are continuous on $[0,1]$ by Proposition~\ref{prop:inputs-T}(a), so the inequality
holds for every $t\in(a,b)$. Finally $\Gamma_\nu'''=\beta^6F$ by~\eqref{eq:plateau-derivatives}, and $G(t)>0$ because
$U_t>0$.
\end{proof}

At zero temperature, the proof of~\cite[Proposition~5.1]{OAI281} uses such approximants through~\cite[Lemma~2.3]{OAI281}
and also approximates the terminal datum $|x|$, by $M_n^{-1}\log(2\cosh M_nx)$ with $M_n\to\infty$. At positive temperature the datum $\log\cosh x$ corresponds to the fixed value $K=\beta$ in
Proposition~\ref{prop:finite-step}, which takes the place of $M_n$, so the passage to the limit needs only the weak
convergence $\nu_n\to\nu$.

{\small\raggedright

}

\end{document}